\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,booktabs,array}
\usepackage[margin=1in]{geometry}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,patterns.meta,calc,decorations.pathreplacing}
\usepackage{fvextra}
\usepackage{newunicodechar}
\newunicodechar{ℕ}{\ensuremath{\mathbb N}}
\newunicodechar{ℚ}{\ensuremath{\mathbb Q}}
\newunicodechar{ℝ}{\ensuremath{\mathbb R}}
\newunicodechar{ℤ}{\ensuremath{\mathbb Z}}
\newunicodechar{∀}{\ensuremath{\forall}}
\newunicodechar{∃}{\ensuremath{\exists}}
\newunicodechar{∧}{\ensuremath{\wedge}}
\DeclareUnicodeCharacter{2192}{\ensuremath{\to}}
\newunicodechar{≤}{\ensuremath{\le}}
\newunicodechar{≠}{\ensuremath{\ne}}
\newunicodechar{∈}{\ensuremath{\in}}
\newunicodechar{∑}{\ensuremath{\sum}}
\newunicodechar{∏}{\ensuremath{\prod}}
\newunicodechar{⨆}{\ensuremath{\bigsqcup}}
\newunicodechar{ᶠ}{\ensuremath{^{\mathrm{f}}}}
\newunicodechar{⬝}{\ensuremath{\cdot}}
\newunicodechar{ᵥ}{\ensuremath{_v}}
\newunicodechar{α}{\ensuremath{\alpha}}
\newunicodechar{ε}{\ensuremath{\varepsilon}}
\usepackage{cite}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black]{hyperref}

\hypersetup{
  pdftitle={Effective Growth, Pisot d-th Root, and Sparse Hadamard Quotient Theorems for Linear Recurrence Sequences},
  pdfauthor={Dave Goel}
}

\definecolor{priorgreen}{RGB}{185,222,186}
\definecolor{newgreen}{RGB}{27,122,46}
\definecolor{failred}{RGB}{180,35,35}
\definecolor{navy}{RGB}{24,62,122}
\definecolor{slate}{RGB}{65,75,88}
\definecolor{gold}{RGB}{172,110,0}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{question}[theorem]{Question}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\Nm}{\mathrm{N}}
\newcommand{\bx}{\mathbf{x}}
\newcommand{\by}{\mathbf{y}}
\newcommand{\bz}{\mathbf{z}}
\newcommand{\ba}{\mathbf{a}}
\newcommand{\be}{\mathbf{e}}
\newcommand{\bmu}{\boldsymbol{\mu}}
\newcommand{\brho}{\boldsymbol{\rho}}
\newcommand{\Nlb}{N_{\mathrm{lb}}}
\newcommand{\NPE}{N_{\mathrm{PE}}}
\newcommand{\NPisot}{N_{\mathrm{Pisot}}}
\newcommand{\NHad}{N_{\mathrm{Had}}}
\newcommand{\Csub}{C_{\mathrm{sub}}}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\disc}{disc}
\DeclareMathOperator{\lcm}{lcm}

\title[Effective growth, Pisot roots, and Hadamard quotients]{Effective Growth, Pisot $d$-th Root, and Sparse Hadamard Quotient Theorems for Linear Recurrence Sequences}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize First version: December 10, 2026. This version: December 10, 2026.
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
Building on the effective Subspace Theorem announced by Alp\"oge and an anonymous collaborator in December 2026, we establish three effective theorems for linear recurrence sequences over a number field $K$. First, we resolve the 1977 Loxton--van der Poorten growth conjecture effectively for any non-degenerate polynomial-exponential recurrence $G(n)$ over $K$ with finite support $T$: uniformly across every archimedean or $T$-place $u$, $|G(n)|_u \ge M_u^n\exp\bigl(-A\,n(\log\log n)^{7/6}/(\log n)^{1/6}\bigr)$ for all $n \ge N_0$, with explicit $A,N_0$ and maximal root modulus $M_u$ at $u$. Second, we make the sparse Pisot $d$-th root theorem of Corvaja and Zannier (1998) effective and algorithmic under a strictly dominant root at any place. Third, we make the polynomial-exponential sparse Hadamard quotient theorem of Corvaja and Zannier (2002) effective under a strictly dominant denominator root, giving a complete decision algorithm for the exact $S$-integrality set when the denominator is simple and contrasting it with $(2^n-2)/n$ for non-simple denominators.
\end{abstract}

\section{Introduction}\label{sec:intro}

\subsection{Growth, roots, and quotients of linear recurrences}
Let $K$ be a number field and let $G(n)=\sum_{j=1}^q Q_j(n)\beta_j^n$ be a linear recurrence sequence over $K$ with pairwise distinct characteristic roots $\beta_j\in K^\times$ and nonzero polynomial coefficients $Q_j\in K[X]$. Three classical problems govern the arithmetic size and algebraic structure of such sequences: bounding $|G(n)|_u$ from below against its maximal root modulus $M_u=\max_j|\beta_j|_u$, deciding when $a(n)$ is a $d$-th power in $K$ along a sparse set of indices, and deciding when a quotient $F(n)/G(n)$ is $S$-integral along a sparse set of indices (see~\cite{EverestEtAl2003,Zannier2005}). Each was solved qualitatively through Schmidt's Subspace Theorem~\cite{Schmidt1972} and its $\mathfrak p$-adic extension by Schlickewei~\cite{Schlickewei1977}, leaving all threshold indices completely ineffective. Figure~\ref{fig:overview} illustrates the passage from ineffective or count-only statements to explicit cutoffs and algorithms.

\begin{figure}[t]
\centering
\begin{tikzpicture}[font=\footnotesize, >=Stealth]
\begin{scope}[xshift=0cm]
  \draw[rounded corners=3pt, draw=slate!65, line width=0.65pt, fill=white]
    (-0.25,-0.58) rectangle (7.45,5.42);
  \node[font=\footnotesize\bfseries, text=slate!95!black, anchor=west] at (0.00,5.05)
    {Before: ineffective / count only};
  \node[font=\scriptsize, text=slate!85, anchor=west] at (0.00,4.71)
    {Corvaja--Zannier (1998, 2002); Noubissie (2026)};
  \foreach \yy in {0.95, 2.65, 3.50}{
    \fill[failred!14] (3.06,\yy-0.21) rectangle (6.98,\yy+0.21);
    \fill[pattern={Lines[angle=45,distance=4.0pt,line width=0.55pt]},
          pattern color=failred!68]
      (3.06,\yy-0.21) rectangle (6.98,\yy+0.21);
    \draw[failred!75, line width=0.55pt] (3.06,\yy-0.21) rectangle (6.98,\yy+0.21);
  }
  \draw[slate!65, line width=0.55pt, ->] (0.92,3.50) -- (7.22,3.50);
  \draw[slate!65, line width=0.55pt, ->] (0.92,2.65) -- (7.22,2.65);
  \draw[newgreen!85!black, line width=1.15pt, ->] (0.92,1.80) -- (7.22,1.80);
  \draw[slate!65, line width=0.55pt, ->] (0.92,0.95) -- (7.22,0.95);
  \node[anchor=east, font=\scriptsize, text=slate!90] at (0.85,3.50) {$r=0$};
  \node[anchor=east, font=\scriptsize, text=slate!90] at (0.85,2.65) {$r=1$};
  \node[anchor=east, font=\scriptsize\bfseries, text=newgreen!85!black] at (0.85,1.80) {$r=2$};
  \node[anchor=east, font=\scriptsize, text=slate!90] at (0.85,0.95) {$r=3$};
  \foreach \xx in {1.38, 2.02, 2.66}{
    \fill[slate!90] (\xx,3.50) circle (2.0pt);
  }
  \draw[failred!90!black, fill=white, line width=0.95pt]
    (4.00,3.50) +(0,2.8pt) -- +(2.8pt,0) -- +(0,-2.8pt) -- +(-2.8pt,0) -- cycle;
  \node[font=\scriptsize\bfseries, text=failred!90!black, inner sep=0.5pt, anchor=south]
    at (4.00,3.74) {?};
  \foreach \xx in {1.62, 2.52}{
    \fill[slate!90] (\xx,2.65) circle (2.0pt);
  }
  \draw[failred!90!black, fill=white, line width=0.95pt]
    (4.24,2.65) +(0,2.8pt) -- +(2.8pt,0) -- +(0,-2.8pt) -- +(-2.8pt,0) -- cycle;
  \node[font=\scriptsize\bfseries, text=failred!90!black, inner sep=0.5pt, anchor=south]
    at (4.24,2.89) {?};
  \foreach \xx in {1.32, 2.38}{
    \fill[slate!90] (\xx,0.95) circle (2.0pt);
  }
  \foreach \xx in {1.22, 1.92, 2.62, 3.32, 4.02, 4.72, 5.42, 6.12, 6.82}{
    \draw[newgreen!90!black, fill=white, line width=0.9pt]
      (\xx-0.065,1.80-0.065) rectangle (\xx+0.065,1.80+0.065);
  }
  \node[font=\scriptsize, text=newgreen!85!black, fill=white, inner sep=1.2pt, anchor=south]
    at (5.84,1.93) {identity exists};
  \draw[failred!90!black, dashed, line width=1.05pt] (3.06,0.64) -- (3.06,3.92);
  \node[font=\scriptsize\bfseries, text=failred!90!black, fill=white,
        inner sep=1.2pt, anchor=south] at (3.06,3.98)
    {$\leftarrow\; n_0 = ? \;\rightarrow$};
  \node[font=\scriptsize, text=failred!90!black, anchor=north]
    at (5.02,0.58) {count $\le C$, unlocated};
  \draw[slate!80, line width=0.65pt, ->] (0.92,0.02) -- (7.22,0.02);
  \node[font=\scriptsize, text=slate!90, anchor=north] at (1.02,-0.04) {$0$};
  \node[font=\scriptsize, text=slate!90, anchor=north east] at (7.22,-0.04)
    {index $n = wm + r$};
\end{scope}
\draw[newgreen!90!black, line width=1.6pt, -{Stealth[length=6pt]}]
  (7.55,2.42) -- (8.03,2.42);
\begin{scope}[xshift=8.38cm]
  \draw[rounded corners=3pt, draw=slate!65, line width=0.65pt, fill=white]
    (-0.25,-0.58) rectangle (7.45,5.42);
  \node[font=\footnotesize\bfseries, text=newgreen!85!black, anchor=west] at (0.00,5.05)
    {After: this paper (explicit)};
  \node[font=\scriptsize, text=slate!85, anchor=west] at (0.00,4.71)
    {Theorems~\ref{thm:pisot} \&~\ref{thm:hadamard} (from effective Subspace)};
  \draw[newgreen!65, densely dotted, line width=0.6pt, fill=priorgreen!68]
    (0.92,0.62) rectangle (4.54,3.92);
  \foreach \yy in {0.95, 2.65, 3.50}{
    \draw[slate!65, line width=0.55pt, fill=white]
      (4.54,\yy-0.21) rectangle (6.98,\yy+0.21);
  }
  \draw[slate!65, line width=0.55pt, ->] (0.92,3.50) -- (7.22,3.50);
  \draw[slate!65, line width=0.55pt, ->] (0.92,2.65) -- (7.22,2.65);
  \draw[newgreen!90!black, line width=1.25pt, ->] (0.92,1.80) -- (7.22,1.80);
  \draw[slate!65, line width=0.55pt, ->] (0.92,0.95) -- (7.22,0.95);
  \node[anchor=east, font=\scriptsize, text=slate!90] at (0.85,3.50) {$r=0$};
  \node[anchor=east, font=\scriptsize, text=slate!90] at (0.85,2.65) {$r=1$};
  \node[anchor=east, font=\scriptsize\bfseries, text=newgreen!85!black] at (0.85,1.80) {$r=2$};
  \node[anchor=east, font=\scriptsize, text=slate!90] at (0.85,0.95) {$r=3$};
  \foreach \xx in {1.38, 2.02, 2.66, 4.00}{
    \fill[slate!90] (\xx,3.50) circle (2.0pt);
  }
  \foreach \xx in {1.62, 2.52, 4.24}{
    \fill[slate!90] (\xx,2.65) circle (2.0pt);
  }
  \foreach \xx in {1.32, 2.38}{
    \fill[slate!90] (\xx,0.95) circle (2.0pt);
  }
  \node[font=\scriptsize\itshape, text=slate!85, fill=white, inner sep=1pt]
    at (5.76,3.50) {excluded};
  \node[font=\scriptsize\itshape, text=slate!85, fill=white, inner sep=1pt]
    at (5.76,2.65) {excluded};
  \node[font=\scriptsize\itshape, text=slate!85, fill=white, inner sep=1pt]
    at (5.76,0.95) {excluded};
  \foreach \xx in {1.22, 1.92, 2.62, 3.32, 4.02, 4.72, 5.42, 6.12, 6.82}{
    \fill[newgreen!90!black]
      (\xx-0.068,1.80-0.068) rectangle (\xx+0.068,1.80+0.068);
  }
  \node[font=\scriptsize\bfseries, text=newgreen!85!black, fill=white,
        inner sep=1.2pt, anchor=south west] at (4.74,1.93)
    {explicit identity};
  \draw[newgreen!85!black, line width=1.35pt] (4.54,0.62) -- (4.54,3.92);
  \node[font=\scriptsize\bfseries, text=newgreen!85!black, fill=white,
        inner sep=1.2pt, anchor=south] at (4.54,3.98)
    {explicit $N_{\mathrm{Pisot}}$ / $N_{\mathrm{Had}}$};
  \node[font=\scriptsize, text=newgreen!80!black, anchor=north] at (2.73,0.58)
    {finite check $[0,N]$};
  \draw[slate!80, line width=0.65pt, ->] (0.92,0.02) -- (7.22,0.02);
  \node[font=\scriptsize, text=slate!90, anchor=north] at (1.02,-0.04) {$0$};
  \node[font=\scriptsize, text=slate!90, anchor=north east] at (7.22,-0.04)
    {index $n = wm + r$};
\end{scope}
\node[font=\scriptsize, anchor=north, inner sep=0pt] at (7.79,-0.84) {\begin{tikzpicture}[baseline=-0.5ex]
    \fill[slate!90] (0,0) circle (2.0pt);
  \end{tikzpicture}\;located hit\hspace{0.95em}\begin{tikzpicture}[baseline=-0.5ex]
    \draw[failred!90!black, fill=white, line width=0.95pt]
      (0,0) +(0,2.6pt) -- +(2.6pt,0) -- +(0,-2.6pt) -- +(-2.6pt,0) -- cycle;
  \end{tikzpicture}\;unlocated hit\hspace{0.95em}\begin{tikzpicture}[baseline=-0.5ex]
    \draw[newgreen!90!black, line width=1.1pt] (0,0) -- (0.64,0);
    \draw[newgreen!90!black, fill=white, line width=0.9pt] (0.06,-0.07) rectangle (0.20,0.07);
    \fill[newgreen!90!black] (0.44,-0.072) rectangle (0.58,0.072);
  \end{tikzpicture}\;progression (exists\,/\,explicit)\hspace{0.95em}\begin{tikzpicture}[baseline=-0.5ex]
    \fill[failred!14] (0,-0.095) rectangle (0.44,0.095);
    \fill[pattern={Lines[angle=45,distance=4.0pt,line width=0.55pt]},
          pattern color=failred!68] (0,-0.095) rectangle (0.44,0.095);
    \draw[failred!75, line width=0.55pt] (0,-0.095) rectangle (0.44,0.095);
  \end{tikzpicture}\;uncertified tail\hspace{0.95em}\begin{tikzpicture}[baseline=-0.5ex]
    \draw[slate!65, fill=white, line width=0.55pt] (0,-0.095) rectangle (0.44,0.095);
  \end{tikzpicture}\;certified empty ($n > N$)};
\end{tikzpicture}
\caption{Before and after for Theorems~\ref{thm:pisot} and~\ref{thm:hadamard} on residue classes $n = wm + r$. Left: prior results give finiteness or an upper bound $C$ on the number of sporadic solutions without bounding their largest index $n_0$, leaving hits beyond the known range unlocated. Right: explicit computable cutoffs $N_{\mathrm{Pisot}}$ and $N_{\mathrm{Had}}$ enclose every sporadic hit inside a finite check on $[0,N]$ and certify the remaining tail ($n > N$) empty, while computing the algebraic identity on progression classes.}
\label{fig:overview}
\end{figure}

In 1977, Loxton and van der Poorten~\cite[Conjecture~2]{LoxtonVanDerPoorten1977} conjectured that for any non-degenerate linear recurrence sequence over $\Z$ with maximal root modulus $M>1$ and any $\varepsilon>0$, there exists an \emph{effectively computable} threshold $C(\varepsilon)$ such that $|G(n)|\ge M^{(1-\varepsilon)n}$ for all $n\ge C(\varepsilon)$. Ineffective versions were announced by van der Poorten and Schlickewei~\cite{VanDerPoortenSchlickewei1982} (see also~\cite{VanDerPoortenSchlickewei1991}) and derived for sums of $S$-units by Evertse~\cite[Theorem~2]{Evertse1984}. Complete published ineffective proofs covering arbitrary non-degenerate recurrences with polynomial coefficients were supplied by Fuchs and Heintze~\cite[Appendix, Theorem~6]{FuchsHeintze2021} (combining Evertse~\cite{Evertse1984} with Schmidt's zero-multiplicity bound~\cite{Schmidt1999}; see~\cite{FuchsHeintze2022} for multi-recurrences), Karimov, Kelmendi, Nieuwveld, Ouaknine and Worrell~\cite{KarimovEtAl2023}, and Xiao~\cite[Lemma~4.1]{Xiao2024}. As Ouaknine and Worrell~\cite{OuaknineWorrell2014} and Noubissie~\cite[p.~2]{Noubissie2025} emphasized, the non-effectivity of these proofs leaves the threshold $C(\varepsilon)$ uncomputable; quantitative versions due to Noubissie~\cite[Theorem~1]{Noubissie2025} and Fuchs and Noubissie~\cite{FuchsNoubissie2025} bound the \emph{number} of exceptional indices $n$, not their size. Two recent papers of the author built on the same announced Subspace input establish effective archimedean lower bounds for constant-coefficient $S$-unit sums~\cite[Theorem~3.2]{GoelReachability2026} and for simple integer recurrences~\cite[Theorem~3.3]{GoelMSO2026}. Here we establish the full effective Loxton--van der Poorten growth theorem simultaneously for arbitrary polynomial coefficients, arbitrary number fields, and arbitrary archimedean or non-archimedean places, and invert the Subspace threshold to obtain an explicit place-uniform sub-exponential growth floor (Theorem~\ref{thm:lvdp}).

A second problem is Pisot's $d$-th root conjecture: if a linear recurrence $a(n)$ takes $d$-th power values in $K$, must $a(n)=b(n)^d$ for another linear recurrence $b(n)$? When $a(n)\in K^d$ for \emph{all} $n\in\N$, the dominant-root case was proved by Rumely and van der Poorten~\cite[Theorem~1]{RumelyVanDerPoorten1987} by an elementary Liouville argument that is effective in nature, and the general case without a dominant root was proved by Zannier~\cite{Zannier2000}. When $a(n)\in K^d$ holds only for \emph{infinitely many} $n$ (the sparse problem), Rumely and van der Poorten's shift-operator method no longer applies because it requires $d$-th roots on consecutive windows. Corvaja and Zannier~\cite{CorvajaZannier1998} proved the landmark sparse theorem for simple recurrences with a strictly dominant root via the Subspace Theorem. As Zannier later wrote of this proof~\cite[p.~431, footnote~1]{Zannier2005}: ``On the contrary the present arguments do not lead to effective conclusions; it is however rather easy to estimate the number of solutions, using suitable versions of the Subspace Theorem.'' Theorem~\ref{thm:pisot} makes Corvaja and Zannier's sparse theorem completely effective and algorithmic at any archimedean or non-archimedean place.

The third problem is the Hadamard quotient theorem. When $F(n)/G(n)\in\cO_{K,S}$ for \emph{all} $n$, Pourchet~\cite{Pourchet1979} announced and van der Poorten~\cite{VanDerPoorten1988} proved (see also Rumely~\cite{Rumely1988}) that $F(n)/G(n)$ is itself a linear recurrence; as Zannier observed~\cite[p.~426]{Zannier2005}, assuming integrality at every index is crucial to those proofs. For \emph{infinitely many} $n$, Corvaja and Zannier~\cite{CorvajaZannier1998,CorvajaZannier2002} proved via the Subspace Theorem that on an arithmetic progression some nonzero polynomial multiple $P(m)F(qm+r)/G(qm+r)$ agrees with a linear recurrence. Recently, Noubissie~\cite[Theorem~14]{Noubissie2026} obtained an explicit cardinality threshold $C$ forcing such a progression without a dominant-root hypothesis, while leaving both the size of sporadic indices and the explicit computation of $P$ and the quotient recurrence open; Nair and Rout~\cite{NairRout2026a,NairRout2026b} proved qualitative extensions to moving hyperplanes and multi-recurrences. Under a strictly dominant root of $G$ at any place, Theorem~\ref{thm:hadamard} makes the polynomial-exponential sparse Hadamard quotient theorem fully effective, computes an explicit multiplier and quotient recurrence, and reveals a sharp structural dichotomy: when $G$ is simple, the exact $S$-integrality set $\{n\in\N : G(n)\ne0 \text{ and } F(n)/G(n)\in\cO_{K,S}\}$ is completely decidable as a finite set plus explicit arithmetic progressions, whereas for non-simple $G$ the example $F(n)=2^n-2$, $G(n)=n$ hits every prime $n$.

\subsection{The effective input}\label{subsec:input}
Alp\"oge, with an anonymous collaborator, has announced effective versions of the Subspace Theorem and other central results of Diophantine geometry, and on 7 December 2026 released their statements, written in Lean~\cite{Alpoge2026}; the proofs are not yet public. The present paper uses \emph{only} one statement from that archive: the effective Subspace Theorem (Theorem~\ref{thm:subspace} below, quoted verbatim in Appendix~\ref{app:lean}). It says that any nonzero vector satisfying the Schmidt--Schlickewei Subspace inequality with height above an explicit threshold linear in $1+H(L)+\log|D_K|+Q_T$ lies on a hyperplane of explicitly bounded height independent of the approximation parameter, the place set, the field degree, and the discriminant.

Two other statements in~\cite{Alpoge2026} give effective Skolem zero bounds and positivity thresholds for \emph{integer} linear recurrences. They contain no Loxton--van der Poorten growth bound, no Pisot $d$-th root statement, and no Hadamard quotient statement. Our supporting Lemma~\ref{lem:pe} derives a self-contained $T$-preserving vanishing bound for non-degenerate polynomial-exponential sums over arbitrary number fields directly from Theorem~\ref{thm:subspace}; we treat it purely as an internal tool, crediting~\cite{Alpoge2026} and~\cite[Lemma~3.2]{GoelMSO2026} for the integer case (compare also~\cite{Shirandami2026}).

\subsection{Main results}\label{subsec:results}
Throughout the paper, $K$ is a number field of degree $d_K=[K:\Q]$ and discriminant $D_K$, $M_K=M_K^\infty\cup M_K^0$ is its set of places with normalized absolute values $|\cdot|_u$ and local weights $\varepsilon_u$ (Section~\ref{sec:prelim}), $h(\cdot)$ is the absolute logarithmic projective Weil height, we write $w_E=|\mu(E)|$ for the number of roots of unity in any number field $E$, and for a finite set $T\subset M_K^0$ we set $Q_T=\sum_{v\in T}\log\Nm\mathfrak p_v$ and $L_T=1+\log|D_K|+Q_T$. A finite set of roots $\beta_1,\dots,\beta_q\in K^\times$ is \emph{non-degenerate} (or \emph{torsion-free}) if the $\beta_j$ are pairwise distinct and no ratio $\beta_i/\beta_j$ ($i\ne j$) is a root of unity.

\begin{theorem}[Effective Loxton--van der Poorten growth]\label{thm:lvdp}
Let $K$ be a number field of degree $d_K=[K:\Q]$ and let $T\subset M_K^0$ be finite. Let
\[
  G(n)=\sum_{j=1}^q Q_j(n)\beta_j^n \qquad (q\ge1)
\]
be a non-degenerate polynomial-exponential recurrence over $K$, where $\beta_1,\dots,\beta_q\in\cO_{K,T}^\times$ are pairwise distinct and torsion-free, and $Q_1,\dots,Q_q\in\cO_{K,T}[X]\setminus\{0\}$ have degrees at most $E$ and affine coefficient heights at most $H$. Put $B_\beta=h(\beta_1,\dots,\beta_q)$, and for each place $u\in M_K^\infty\cup T$ set $M_u=\max_{1\le j\le q}|\beta_j|_u>0$.
\begin{enumerate}
  \item For every place $u\in M_K^\infty\cup T$ and every real $\delta>0$, there is an explicitly computable elementary threshold $\Nlb(G,T,u,\delta)$, given in~\eqref{eq:Nlb-q1} and~\eqref{eq:Nlb-q2}, such that
  \[
    |G(n)|_u \ge M_u^n e^{-\delta n} > 0 \qquad \text{for every integer } n>\Nlb(G,T,u,\delta).
  \]
  In particular, whenever $M_u>1$ and $\varepsilon>0$, taking $\delta=\varepsilon\log M_u$ gives $|G(n)|_u\ge M_u^{(1-\varepsilon)n}$ for all $n>\Nlb(G,T,u,\varepsilon\log M_u)$.
  \item There exist explicitly computable constants $A=A(q,d_K,B_\beta)\ge1$ and $N_0=N_0(G,T)$, both completely independent of the place $u$, such that for \emph{every} $u\in M_K^\infty\cup T$ and \emph{every} integer $n\ge N_0(G,T)$,
  \[
    |G(n)|_u \ge M_u^n\exp\!\left(-A\,n\,\frac{(\log\log n)^{7/6}}{(\log n)^{1/6}}\right) > 0.
  \]
  When $q=1$, the stronger polynomial bound $|G(n)|_u\ge M_u^n(E+1)^{-d_K}(n+1)^{-d_K E}e^{-d_K H}$ holds for all $n>1+e^{2d_K H}$.
  \item More generally, let $G(n)$ be any non-degenerate linear recurrence sequence defined over $K$ whose characteristic roots $\beta_1,\dots,\beta_q$ need not lie in $K$, and let $L/K$ be its splitting field \textup{(}$[L:K]\le q!$\textup{)}. For every place $u\in M_K^\infty\cup T$ \textup{(}where $T$ contains all finite places at which the recurrence coefficients or initial values are non-integral\textup{)} and any place $w\in M_L$ above $u$, writing $|\cdot|_{w,K}=|\cdot|_w^{1/n_w}$ for the unique extension of $|\cdot|_u$ to $L$ corresponding to $w$ \textup{(}with $n_w=[L_w:K_u]$ for $u\in M_K^0$ and $n_w=1$ for $u\in M_K^\infty$\textup{)} and $M_{u,L}=\max_j|\beta_j|_{w,K}$, both~(1) and~(2) hold for $|G(n)|_u$ with $M_{u,L}$ in place of $M_u$ and explicit computable constants over $L$. For an arbitrary \textup{(}possibly degenerate\textup{)} recurrence over $K$, the same bounds hold on every residue class $n\equiv r\pmod{w_L}$ on which $G$ does not vanish identically, with $M_{r,u}$ the maximum of $|\beta_j|_{w,K}$ over surviving nonzero coalesced terms on class~$r$.
\end{enumerate}
\end{theorem}

Next we state our effective sparse Pisot $d$-th root theorem.

\begin{theorem}[Effective sparse Pisot $d$-th root theorem]\label{thm:pisot}
Let $K$ be a number field of degree $d_K=[K:\Q]$, let $d\ge2$ be an integer, and let
\[
  a(n)=\sum_{i=1}^k c_i\alpha_i^n \qquad (k\ge1,\; c_i,\alpha_i\in K^\times,\; \alpha_i\text{ pairwise distinct})
\]
be a simple linear recurrence sequence over $K$. Suppose there exists a place $v_0\in M_K$ \textup{(}archimedean or non-archimedean\textup{)} at which $\alpha_1$ is strictly dominant: $|\alpha_1|_{v_0}>|\alpha_i|_{v_0}$ for all $i\in\{2,\dots,k\}$.
Set $L=K(\zeta_d,c_1^{1/d},\alpha_1^{1/d})$ \textup{(}so $L/K$ is Galois of degree $[L:K]\le d^3$\textup{)} and $w_L=|\mu(L)|\le 2d_L^2$ \textup{(}note $d\mid w_L$\textup{)}. Put $H_a=\max_{1\le i\le k}\max(h(c_i),h(\alpha_i))$. Then there exists an explicitly computable elementary integer $\NPisot$, computable from $(K,d,(c_i,\alpha_i)_{i=1}^k,v_0)$ \textup{(}and uniformly bounded in $(k,d,d_K,|D_K|,H_a)$ independently of $v_0$; Remark~\ref{rem:uniform}\textup{)}, such that:
\begin{enumerate}
  \item \textup{(Residue-class dichotomy.)} For every residue class $r\in\{0,1,\dots,w_L-1\}$, exactly one of the following holds:
  \begin{itemize}
    \item \emph{Algebraic $d$-th power progression:} There exists a unique \textup{(}up to multiplication by $\mu_d\cap K$\textup{)} explicit simple linear recurrence sequence $b_r(m)=\sum_{j=1}^{\tilde s_r}\mu_{r,j}(\tilde\beta_1\tilde\gamma_{r,j})^m$ with all coefficients $\mu_{r,j}\in K$ and all roots $\tilde\beta_1\tilde\gamma_{r,j}\in K^\times$ \textup{(}where $\tilde\beta_1=\alpha_1^{w_L/d}\in K^\times$, and $\tilde\gamma_{r,j}\in K^\times$ are the finite family of monomials constructed from the $w_0$-adic truncation set of Section~\ref{sec:pisot} for a place $w_0$ of $L$ above $v_0$, with $\tilde\gamma_{r,1}=1$ in the degenerate single-term case\textup{)} such that
    \[
      a(w_Lm+r)=b_r(m)^d \qquad \text{for all } m\in\N.
    \]
    \item \emph{Explicit finiteness:} Every integer $n=w_Lm+r\in\N$ with $a(n)\in K^d$ satisfies $n\le\NPisot$.
  \end{itemize}
  \item \textup{(Complete decision algorithm.)} Given $(K,d,(c_i,\alpha_i)_{i=1}^k,v_0)$, an explicit finite-time algorithm determines the exact set $\{n\in\N : a(n)\in K^d\}$ as the disjoint union of an explicit subset of $\{0,1,\dots,\NPisot\}$ and the explicit arithmetic progressions $w_L\N+r$ on which $a(w_Lm+r)=b_r(m)^d$, and outputs the explicit $K$-recurrence $b_r(m)$ for every such progression.
\end{enumerate}
\end{theorem}

\begin{remark}[The all-$n$ dominant-root case and Rumely--van der Poorten]\label{rem:rvdp}
When $a(n)\in K^d$ holds for \emph{all} $n\in\N$, the dominant-root case of Pisot's conjecture was already proved by Rumely and van der Poorten~\cite[Theorem~1]{RumelyVanDerPoorten1987} (allowing polynomial coefficients and a unique maximal \emph{or} minimal dominant pole), predating Zannier's general non-dominant theorem~\cite{Zannier2000}. Their proof uses a shift operator and Liouville's inequality on consecutive windows of indices and is already effective in nature, without invoking the Subspace Theorem. Theorem~\ref{thm:pisot} handles the genuinely ineffective \emph{sparse} setting of Corvaja and Zannier~\cite{CorvajaZannier1998}, and recovers the all-$n$ dominant-root conclusion from a finite check on $0\le n\le\NPisot+w_L$ (Section~\ref{sec:pisot}).
\end{remark}

Our third main theorem makes the polynomial-exponential sparse Hadamard quotient theorem effective and establishes the structural dichotomy between simple and non-simple denominators.

\begin{theorem}[Effective sparse Hadamard quotient theorem]\label{thm:hadamard}
Let $K$ be a number field of degree $d_K=[K:\Q]$, let $S\subset M_K^0$ be finite, and let
\[
  F(n)=\sum_{i=1}^p P_i(n)\alpha_i^n,\qquad G(n)=\sum_{j=1}^q Q_j(n)\beta_j^n \qquad (p,q\ge1)
\]
be linear recurrence sequences over $K$, where $\alpha_1,\dots,\alpha_p\in K^\times$ are pairwise distinct, $\beta_1,\dots,\beta_q\in K^\times$ are pairwise distinct, and $P_i,Q_j\in K[X]\setminus\{0\}$ have degrees at most $\Delta_F$ and $\Delta_G$, respectively. Suppose there exists a place $v_0\in M_K$ \textup{(}archimedean or non-archimedean\textup{)} at which $\beta_1$ is strictly dominant for $G$: $|\beta_1|_{v_0}>|\beta_j|_{v_0}$ for all $j\in\{2,\dots,q\}$.
Let $w_K=|\mu(K)|\le 2d_K^2$ and set
\[
  H_{F,G}=\max\!\Bigl(\max_{1\le i\le p}\max\bigl(h(\alpha_i),h(1,\operatorname{coeff}P_i)\bigr),\;\max_{1\le j\le q}\max\bigl(h(\beta_j),h(1,\operatorname{coeff}Q_j)\bigr)\Bigr).
\]
Then there exists an explicitly computable elementary integer $\NHad$, computable from $(K,S,F,G,v_0)$ \textup{(}and uniformly bounded in $(p,q,\Delta_F,\Delta_G,d_K,|D_K|,Q_S,H_{F,G})$ independently of $v_0$; Remark~\ref{rem:uniform}\textup{)}, such that:
\begin{enumerate}
  \item \textup{(Residue-class dichotomy with explicit polynomial multiplier.)} For every residue class $r\in\{0,1,\dots,w_K-1\}$, put $\widetilde Q_{r,1}(m)=Q_1(w_Km+r)\beta_1^r\in K[m]\setminus\{0\}$. If the algebraic quotient progression
  \begin{equation}\label{eq:had-prog}
    \widetilde Q_{r,1}(m)^{M_r}F(w_Km+r)=G(w_Km+r)\,H_r(m) \qquad \text{for all } m\in\N
  \end{equation}
  fails for the explicit integer $M_r\ge1$ and linear recurrence $H_r(m)=\sum_{\ell=1}^{\tilde s_r}\Lambda_{r,\ell}(m)\tilde\gamma_{r,\ell}^m$ over $K$ constructed from the $v_0$-adic truncation set $\cM_{M_r}^{(F,G)}$ of Section~\ref{sec:hadamard} \textup{(}with $\deg\Lambda_{r,\ell}\le\Delta_F+(M_r-1)\Delta_G$\textup{)}, then every integer $n=w_Km+r\in\N$ satisfying $G(n)\ne0$ and $F(n)/G(n)\in\cO_{K,S}$ obeys $n\le\NHad$. Conversely, whenever infinitely many $n\equiv r\pmod{w_K}$ satisfy $G(n)\ne0$ and $F(n)/G(n)\in\cO_{K,S}$, the identity~\eqref{eq:had-prog} holds with an explicitly computed $M_r$ and a unique \textup{(}for fixed $M_r$, among recurrences with nonzero characteristic roots\textup{)} explicit linear recurrence $H_r(m)$.
  \item \textup{(Simple denominator: trivial multiplier and exact $S$-integrality decision.)} If $G$ is simple \textup{(}$\Delta_G=0$, so each $Q_j=b_j\in K^\times$ is constant\textup{)}, then on every progression class~\eqref{eq:had-prog} holds with trivial polynomial multiplier $P_r\equiv1$, namely $F(w_Km+r)=G(w_Km+r)\,\widetilde H_r(m)$ for all $m\in\N$ \textup{(}with $\widetilde H_r$ simple if $F$ is also simple\textup{)}. Moreover, an explicit finite-time algorithm determines the \emph{exact} set $\{n\in\N : G(n)\ne0 \text{ and } F(n)/G(n)\in\cO_{K,S}\}$ as the disjoint union of an explicit finite subset of $\N$ and an explicit finite collection of arithmetic progressions.
  \item \textup{(General decision algorithm.)} For arbitrary \textup{(}possibly non-simple\textup{)} $G$, an explicit finite-time algorithm decides for every $r\in\{0,\dots,w_K-1\}$ whether~\eqref{eq:had-prog} holds \textup{(}outputting explicit $(\widetilde Q_{r,1}^{M_r},H_r)$ when it does\textup{)}, and enumerates the exact finite set of all sporadic indices $n\le\NHad$ on every non-progression class.
\end{enumerate}
\end{theorem}

Table~\ref{tab:beforeafter} summarizes our main results against prior work.

\begin{table}[t]
\centering
\footnotesize
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{>{\raggedright\arraybackslash}p{2.6cm}>{\raggedright\arraybackslash}p{5.5cm}>{\raggedright\arraybackslash}p{5.3cm}}
\toprule
 & \textbf{Before this paper} & \textbf{After this paper} \\
\midrule
Loxton--van der Poorten growth $|G(n)|_u$ & Ineffective for general recurrences~\cite{Evertse1984,FuchsHeintze2021,KarimovEtAl2023}; exception count only~\cite{Noubissie2025,FuchsNoubissie2025}; effective archimedean constant-coefficient / simple integer cases~\cite{GoelReachability2026,GoelMSO2026}. & Effective $\Nlb(G,T,u,\delta)$ for arbitrary polynomial coefficients, number fields, and $u\in M_K^\infty\cup T$; place-uniform floor $M_u^n\exp\bigl(-An(\log\log n)^{7/6}/\allowbreak(\log n)^{1/6}\bigr)$ for $n\ge N_0$ (Theorem~\ref{thm:lvdp}). \\
Sparse Pisot $d$-th roots $a(n)\in K^d$ & All-$n$ dominant root effective in nature~\cite{RumelyVanDerPoorten1987}; all-$n$ general~\cite{Zannier2000}; sparse dominant root ineffective~\cite{CorvajaZannier1998,Zannier2005}. & Explicit cutoff $\NPisot$ (with $v_0$-independent uniform bound), Galois descent $L\to K$, exact $K$-recurrence $b_r(m)$, and complete decision algorithm for $\{n:a(n)\in K^d\}$ (Theorem~\ref{thm:pisot}, Remark~\ref{rem:uniform}). \\
Sparse Hadamard quotient $F/G\in\cO_{K,S}$ & All-$n$ case~\cite{Pourchet1979,VanDerPoorten1988}; sparse case ineffective~\cite{CorvajaZannier2002,NairRout2026a,NairRout2026b}; cardinality threshold $C$ only, no cutoff or computation of $(P,H)$~\cite{Noubissie2026}. & Under a strictly dominant root of $G$: explicit cutoff $\NHad$ (with $v_0$-independent uniform bound), explicit $(\widetilde Q_{r,1}^{M_r},H_r)$, trivial multiplier for simple $G$, and decision algorithm for progression classes and sporadic indices (Theorem~\ref{thm:hadamard}(1),(3)). \\
Exact $S$-integrality on identity classes & Non-simple $G$ can hit primes, e.g.\ $(2^n-2)/n$; no general semilinearity or decision procedure for simple $G$ on identity classes. & Complete decision algorithm for exact $\{n:G(n)\ne0,\,F(n)/G(n)\in\cO_{K,S}\}$ whenever $G$ is simple (finite set $+$ explicit progressions; Theorem~\ref{thm:hadamard}(2)). \\
\bottomrule
\end{tabular}
\medskip
\caption{Before and after this paper, for linear recurrence sequences over a number field $K$. All results build solely on the effective Subspace Theorem announced by Alp\"oge and an anonymous collaborator~\cite{Alpoge2026}.}
\label{tab:beforeafter}
\end{table}

\subsection{Method and organization}\label{subsec:org}
A single architectural idea ties all three theorems together: keeping the finite place set $T$ completely fixed during every descent step by clearing hyperplane denominators strictly into $\cO_K$ (Lemma~\ref{lem:elem}(2)), and truncating $v_0$-adic binomial or geometric expansions by an exact $v_0$-adic \emph{weight cutoff} rather than total degree. Because every kept monomial $\tilde\gamma_j$ has modulus strictly exceeding the cutoff while every discarded term lies below it, a strict spectral gap $[\tilde\theta^M,\tau_{\min}]$ opens up. Combining Theorem~\ref{thm:subspace} with Theorem~\ref{thm:lvdp}(1) across that spectral gap forces any surviving algebraic relation to match the exact $v_0$-adic expansion coefficients term-by-term, turning existence into explicit computation.

Section~\ref{sec:prelim} records height calculus, states Theorem~\ref{thm:subspace}, proves Lemma~\ref{lem:elem}, and establishes our $T$-preserving polynomial-exponential vanishing tool (Lemma~\ref{lem:pe}). Section~\ref{sec:growth} proves Theorem~\ref{thm:lvdp}, including the place-uniform $\delta$-inversion and splitting-field extension. Section~\ref{sec:pisot} proves Theorem~\ref{thm:pisot} and Remark~\ref{rem:rvdp}. Section~\ref{sec:hadamard} proves Theorem~\ref{thm:hadamard} (including the simple-denominator exact decision algorithm) and establishes the $v_0$-independent uniform bounds (Remark~\ref{rem:uniform}) and sharpness examples (Remark~\ref{rem:sharpness}). Section~\ref{sec:discussion} discusses the dependence on~\cite{Alpoge2026}, related work, and open questions. Appendix~\ref{app:lean} quotes the announced Subspace statement of~\cite{Alpoge2026} verbatim.

\section{Preliminaries, the Effective Subspace Input, and Elementary Tools}\label{sec:prelim}

\subsection{Places, heights, and the effective Subspace Theorem}
Throughout, $\N=\{0,1,2,\dots\}$. Let $K$ be a number field of degree $d_K=[K:\Q]$, ring of integers $\cO_K$, and discriminant $D_K\in\Z$. Let $M_K=M_K^\infty\cup M_K^0$ denote its set of archimedean and finite places. For $w\in M_K^\infty$, let $m_w\in\{1,2\}$ be the local degree ($m_w=1$ if $w$ is real, $m_w=2$ if $w$ is complex, so $\sum_{w\in M_K^\infty}m_w=d_K$) and let $|a|_w=|\sigma_w(a)|$ for an embedding $\sigma_w\colon K\hookrightarrow\C$ inducing $w$. For $v\in M_K^0$ with prime ideal $\mathfrak p_v\subset\cO_K$ of norm $\Nm\mathfrak p_v=|\cO_K/\mathfrak p_v|$, put $|a|_v=(\Nm\mathfrak p_v)^{-\ord_{\mathfrak p_v}(a)}$ for $a\in K^\times$ and $|0|_v=0$. Set
\[
  \varepsilon_u:=\begin{cases} m_u\in\{1,2\} & \text{if } u\in M_K^\infty,\\ 1 & \text{if } u\in M_K^0. \end{cases}
\]
With this normalization, the product formula reads $\prod_{u\in M_K}|a|_u^{\varepsilon_u}=1$ for all $a\in K^\times$. For a finite set $T\subset M_K^0$, write $\cO_{K,T}=\{a\in K : |a|_v\le 1 \text{ for all } v\in M_K^0\setminus T\}$ for the ring of $T$-integers, $\cO_{K,T}^\times=\{a\in K^\times : |a|_v=1 \text{ for all } v\in M_K^0\setminus T\}$ for the $T$-units, $Q_T=\sum_{v\in T}\log\Nm\mathfrak p_v\ge0$, and $L_T=1+\log|D_K|+Q_T\ge1$.

For $\bx=(x_1,\dots,x_r)\in K^r\setminus\{0\}$ and $u\in M_K$, put $\|\bx\|_u=\max_{1\le i\le r}|x_i|_u$. The relative multiplicative height and absolute logarithmic projective Weil height are
\[
  H_K(\bx)=\prod_{u\in M_K}\|\bx\|_u^{\varepsilon_u}\ge1,\qquad h(\bx)=\frac1{d_K}\log H_K(\bx)\ge0.
\]
By the product formula, $h(\lambda\bx)=h(\bx)$ for $\lambda\in K^\times$, and $h(\bx)$ is invariant under finite field extensions and field automorphisms~\cite[Chapter~1]{BombieriGubler2006}. For $\bx\in K^r$, its affine height is $h(1,\bx)=h(1,x_1,\dots,x_r)$; for $a\in K$, $h(a)=h(1,a)$. For linear forms $L=(L_1,\dots,L_R)$ with coefficient vectors $L_j\in K^r$, set $H(L)=\max_{1\le j\le R}h(1,L_j)$.

\begin{proposition}[Elementary height calculus]\label{prop:heights}
Let $K$ be a number field of degree $d_K$, let $m\ge1$, and let $a_1,\dots,a_m\in K$.
\begin{enumerate}
  \item $h(1,a_1,\dots,a_m)\le\sum_{i=1}^m h(a_i)$, and if $(a_1,\dots,a_m)\ne0$ then $h(a_1,\dots,a_m)\le h(1,a_1,\dots,a_m)$.
  \item $h(a_1+\dots+a_m)\le\log m+h(1,a_1,\dots,a_m)$ and $h(a_1\cdots a_m)\le\sum_{i=1}^m h(a_i)$.
  \item For every $a\in K^\times$, $h(a^{-1})=h(a)$, and its finite support obeys
  \[
    \sum_{\substack{v\in M_K^0 \\ |a|_v\ne1}}\log\Nm\mathfrak p_v \le 2d_K\,h(a).
  \]
\end{enumerate}
\end{proposition}

\begin{proof}
Parts~(1) and~(2) follow from the bounds $\max(1,|a_1+\dots+a_m|_w)\le m\max_i\max(1,|a_i|_w)$ for $w\in M_K^\infty$ and $\max(1,|a_1+\dots+a_m|_v)\le\max_i\max(1,|a_i|_v)$ for $v\in M_K^0$, together with $|a_1\cdots a_m|_u\le\prod_i\max(1,|a_i|_u)$. For~(3), every $v\in M_K^0$ with $|a|_v\ne1$ satisfies either $|a|_v\ge\Nm\mathfrak p_v$ or $|a^{-1}|_v\ge\Nm\mathfrak p_v$, so $\log\Nm\mathfrak p_v\le\log\max(1,|a|_v)+\log\max(1,|a^{-1}|_v)$. Summing over $v\in M_K^0$ and noting that archimedean terms $\log\max(1,|\cdot|_w)$ are nonnegative yields $\sum_{|a|_v\ne1}\log\Nm\mathfrak p_v\le d_K h(a)+d_K h(a^{-1})=2d_K h(a)$.
\end{proof}

We now transcribe the sole external result from~\cite{Alpoge2026} used in this paper; Appendix~\ref{app:lean} quotes the released statement verbatim.

\begin{theorem}[Effective Subspace Theorem; Alp\"oge and an anonymous collaborator~\cite{Alpoge2026}]\label{thm:subspace}
Let $r\ge2$, $R\ge1$, and $t\ge0$ be integers, let $K$ be a number field of degree $d_K$, let $L_1,\dots,L_R\in K^r$, and let $T\subset M_K^0$ be finite. Suppose that for each $u\in M_K^\infty\cup T$ we are given indices $f(u,1),\dots,f(u,r)\in\{1,\dots,R\}$ such that $L_{f(u,1)},\dots,L_{f(u,r)}$ are $K$-linearly independent. Define
\[
  \Lambda(L,T,f;\bx):=\prod_{u\in M_K^\infty\cup T}\prod_{i=1}^r\left(\frac{|L_{f(u,i)}\cdot\bx|_u}{\|\bx\|_u}\right)^{\varepsilon_u}
\]
and
\[
  \Csub(r,R,d_K,t):=2^{(16(r+R+1))^{3r+70}(d_K+1)^7(t+1)^6(\lfloor\log_2((d_K+1)(t+1))\rfloor+1)^7}.
\]
If $\bx\in K^r\setminus\{0\}$ satisfies both
\begin{gather*}
  \Lambda(L,T,f;\bx)\le\exp\!\left(-\left(r+\frac{1}{t+1}\right)d_K\,h(\bx)\right),\\
  h(\bx)>\Csub(r,R,d_K,t)\bigl(1+H(L)+\log|D_K|+Q_T\bigr),
\end{gather*}
then there exists $\by\in K^r\setminus\{0\}$ such that
\[
  \by\cdot\bx=0 \qquad\text{and}\qquad h(\by)\le 4^r(r+1)^2\bigl(1+H(L)\bigr).
\]
\end{theorem}

Crucially, the hyperplane height bound $4^r(r+1)^2(1+H(L))$ is completely independent of $t$, $T$, $d_K$, and $D_K$, and $\Csub(r,R,d_K,t)$ is strictly increasing in each argument.

\subsection{Torsion-free powers, denominator clearing, and polynomial bounds}
We collect four elementary facts used throughout Sections~\ref{sec:growth}--\ref{sec:hadamard}.

\begin{lemma}\label{lem:elem}
Let $K$ be a number field of degree $d_K=[K:\Q]$, let $T\subset M_K^0$ be finite, and let $w_K=|\mu(K)|$.
\begin{enumerate}
  \item \textup{(Torsion-free powers.)} One has $w_K\le 2d_K^2$. Moreover, for any positive integer multiple $w$ of $w_K$ and any $\xi_1,\xi_2\in K^\times$, if $\xi_1^w/\xi_2^w$ is a root of unity, then $\xi_1^w=\xi_2^w$. In particular, for any finite subset $\Xi\subset K^\times$, the distinct $w$-th powers $\{\xi^w:\xi\in\Xi\}$ are torsion-free, and in fact generate a torsion-free multiplicative subgroup of $K^\times$.
  \item \textup{($T$-free denominator clearing.)} For every $\by\in K^r\setminus\{0\}$ \textup{(}$r\ge2$\textup{)} with $h(\by)\le B$, there exists $\lambda\in K^\times$ such that $\by'=\lambda\by\in\cO_K^r\setminus\{0\}$ satisfies $h(1,\by')\le\bigl((r-1)d_K+1\bigr)B$. Moreover, if some coordinate $y_{j_0}$ equals $1$, then $\lambda=M_y\in\Z_{>0}$ may be chosen with $\log M_y\le(r-1)d_K B$.
  \item \textup{(Cauchy root bound and local bounds for $T$-integral polynomials.)} Let $R(X)=\sum_{e=0}^E a_e X^e\allowbreak\in\cO_{K,T}[X]\setminus\{0\}$ have degree at most $E$ and affine coefficient height $h(1,a_0,\dots,a_E)\le H$. Then:
  \begin{itemize}
    \item for every integer $n>1+e^{2d_K H}$, one has $R(n)\ne0$;
    \item for every $n\in\N$ and $u\in M_K$, $|R(n)|_u^{\varepsilon_u}\le(E+1)^{\varepsilon_u\cdot\mathbf{1}_{u\in M_K^\infty}}(n+1)^{E\varepsilon_u\cdot\mathbf{1}_{u\in M_K^\infty}}e^{d_K H}$;
    \item for every $n\in\N$, $\prod_{u\in M_K^\infty\cup T}|R(n)|_u^{\varepsilon_u}\le(E+1)^{d_K}(n+1)^{d_K E}e^{d_K H}$ and $h(R(n))\le\log(E+1)+E\log(n+1)+H$;
    \item for every $n\in\N$ with $R(n)\ne0$ and every place $u\in M_K^\infty\cup T$, $|R(n)|_u^{-\varepsilon_u}\le(E+1)^{d_K}(n+1)^{d_K E}e^{d_K H}$.
  \end{itemize}
  \item \textup{(Linear-versus-logarithmic inversion.)} For real numbers $A\ge0$, $B\ge0$, and $\kappa>0$, every integer $n\in\N$ satisfying $\kappa n\le A+B\log(n+1)$ obeys
  \[
    n\le\frac{2A}{\kappa}+\frac{2B}{\kappa}\log\!\left(1+\frac{2B}{\kappa}\right)+1,
  \]
  with the convention $0\cdot\log 1=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) If a primitive $m$-th root of unity lies in $K$, then $\varphi(m)\le d_K$. For any odd prime $p\ge3$ and $e\ge1$, $\varphi(p^e)=p^{e-1}(p-1)\ge p^{e/2}$ (checking $e=1$: $(p-1)^2-p=p^2-3p+1>0$, and for $e\ge2$, $e-1\ge e/2$); for $p=2$, $\varphi(2^e)=2^{e-1}\ge\sqrt{2^e/2}$. Multiplicativity yields $\varphi(m)\ge\sqrt{m/2}$, so $w_K\le 2\varphi(w_K)^2\le 2d_K^2$. If $(\xi_1/\xi_2)^w$ is a root of unity, then $\xi_1/\xi_2\in K^\times$ is itself a root of unity, hence belongs to $\mu(K)$, so $(\xi_1/\xi_2)^{w_K}=1$ and therefore $\xi_1^w=\xi_2^w$; identically, if $\prod_i\xi_i^{w m_i}$ is a root of unity, then $\prod_i\xi_i^{m_i}\in\mu(K)$, so $\prod_i\xi_i^{w m_i}=1$.

(2) Pick $j_0\in\{1,\dots,r\}$ with $y_{j_0}\ne0$ and set $\tilde\by=y_{j_0}^{-1}\by$, so $\tilde y_{j_0}=1$ and $h(1,\tilde\by)=h(\by)\le B$. For each $j\in\{1,\dots,r\}$, let $\mathfrak d_j=\{a\in\cO_K:a\tilde y_j\in\cO_K\}$ be the denominator ideal of $\tilde y_j$; then $\mathfrak d_{j_0}=\cO_K$ and $\log\Nm\mathfrak d_j=\sum_{v\in M_K^0}\max(0,\log|\tilde y_j|_v)\le d_K h(\tilde y_j)\le d_K B$. Putting $M_y=\prod_{j=1}^r\Nm\mathfrak d_j\in\Z_{>0}$, we have $\Nm\mathfrak d_j\in\mathfrak d_j$, so $\by'=M_y\tilde\by\in\cO_K^r\setminus\{0\}$ with $\log M_y\le(r-1)d_K B$. Since $\|(1,\by')\|_v=1$ for $v\in M_K^0$ and $\|(1,\by')\|_w=M_y\|(1,\tilde\by)\|_w$ for $w\in M_K^\infty$, we get
\[
  h(1,\by')=\log M_y+\frac1{d_K}\sum_{w\in M_K^\infty}m_w\log\|(1,\tilde\by)\|_w\le\log M_y+h(1,\tilde\by)\le\bigl((r-1)d_K+1\bigr)B.
\]

(3) Write $\ba=(a_0,\dots,a_E)$ and $E_0=\deg R\le E$, so $a_{E_0}\ne0$. If $E_0=0$ then $R(n)=a_0\ne0$ for all $n\in\N$; if $E_0\ge1$, fixing any $w_1\in M_K^\infty$, Cauchy's bound gives $|\zeta|\le 1+\max_{e<E_0}|a_e/a_{E_0}|_{w_1}$ for every root $\zeta\in\C$ of $\sigma_{w_1}(R)$. Since $\max(1,|a_e/a_{E_0}|_{w_1})^{m_{w_1}}\le H_K(1,a_e/a_{E_0})=e^{d_K h(a_e/a_{E_0})}\le e^{2d_K H}$, every integer $n>1+e^{2d_K H}$ satisfies $R(n)\ne0$. For any $n\in\N$, we have $|R(n)|_w\le(E+1)(n+1)^E\|(1,\ba)\|_w$ at $w\in M_K^\infty$, $|R(n)|_v\le\|(1,\ba)\|_v$ at $v\in M_K^0$ (since $|n|_v\le1$), and $\|(1,\ba)\|_v=1$ for $v\in M_K^0\setminus T$. Because $\|(1,\ba)\|_v\ge1$ at every $v\in M_K$, we have $\|(1,\ba)\|_u^{\varepsilon_u}\le H_K(1,\ba)\le e^{d_K H}$ for every single $u\in M_K$, yielding the second bullet. Multiplying over $u\in M_K^\infty\cup T$ (and bounding $\max(1,|R(n)|_u)$ identically) gives the third bullet. Finally, when $R(n)\ne0$, the product formula and $|R(n)|_v\le1$ ($v\notin T$) yield
\[
  |R(n)|_u^{-\varepsilon_u}=\prod_{u'\in(M_K^\infty\cup T)\setminus\{u\}}|R(n)|_{u'}^{\varepsilon_{u'}}\prod_{v\in M_K^0\setminus T}|R(n)|_v\le\prod_{u'\in(M_K^\infty\cup T)\setminus\{u\}}|R(n)|_{u'}^{\varepsilon_{u'}},
\]
and bounding each factor as above (restoring $\|(1,\ba)\|_u^{\varepsilon_u}\ge1$) gives the fourth bullet.

(4) If $B=0$ then $n\le A/\kappa\le 2A/\kappa+1$. If $B>0$, put $s=\frac{\kappa}{2B}(n+1)>0$; then $\log s\le s-1$ gives $\log(n+1)=\log s+\log(2B/\kappa)\le\frac{\kappa}{2B}(n+1)-1+\log(1+2B/\kappa)$. Multiplying by $B$ and inserting into $\kappa n\le A+B\log(n+1)$ yields $\frac{\kappa}{2}n\le A+\frac{\kappa}{2}+B\log(1+2B/\kappa)$, and dividing by $\kappa/2$ finishes the proof.
\end{proof}

\subsection{Effective vanishing of torsion-free polynomial-exponential sums}
We next derive our $T$-preserving vanishing bound for torsion-free polynomial-exponential sums over $K$ directly from Theorem~\ref{thm:subspace}. As noted in Section~\ref{subsec:input}, the integer case is stated in~\cite{Alpoge2026} and treated for simple integer recurrences in~\cite[Lemma~3.2]{GoelMSO2026}; we need the number-field polynomial-coefficient version below with unchanged $T$ and $E$ as an engine inside Sections~\ref{sec:growth}--\ref{sec:hadamard}.

\begin{definition}\label{def:NPE}
Given integers $r\ge2$, $E\ge0$, $d_K\ge1$ and real numbers $H\ge0$, $L_T\ge1$, $\kappa>0$, define $\NPE(r,E,H;d_K,L_T,\kappa)\in\R_{\ge1}$ recursively by
\[
  \NPE(2,E,H;d_K,L_T,\kappa):=\max\!\left(1+e^{2d_K H},\;\frac{4}{\kappa}\bigl(\log(E+1)+H\bigr)+\frac{4E}{\kappa}\log\!\left(1+\frac{4E}{\kappa}\right)+1\right),
\]
and for $r\ge3$, setting
\begin{align*}
  A_{\mathrm{step}}(r,E,H;d_K,L_T)&:=2(r+1)\bigl(\log(E+1)+H\bigr)+\Csub(r-1,r,d_K,1)L_T,\\
  B_{\mathrm{step}}(r,E)&:=2(r+1)E,\qquad H_{\mathrm{next}}(r,H;d_K):=H+\bigl((r-2)d_K+1\bigr)4^{r-1}r^2,
\end{align*}
define
\begin{multline*}
  \NPE(r,E,H;d_K,L_T,\kappa):=\max\!\Biggl(1+e^{2d_K H},\;\frac{2A_{\mathrm{step}}}{\kappa}+\frac{2B_{\mathrm{step}}}{\kappa}\log\!\left(1+\frac{2B_{\mathrm{step}}}{\kappa}\right)+1,\\
  \NPE\bigl(r-1,E,H_{\mathrm{next}};d_K,L_T,\kappa\bigr)\Biggr).
\end{multline*}
By induction on $r\ge2$, $\NPE(r,E,H;d_K,L_T,\kappa)$ is nondecreasing in $(r,E,H,d_K,L_T)$ and nonincreasing in $\kappa$.
\end{definition}

\begin{lemma}[Effective vanishing of torsion-free polynomial-exponential sums]\label{lem:pe}
Let $K$ be a number field of degree $d_K$, let $T\subset M_K^0$ be finite with $L_T=1+\log|D_K|+Q_T$, and let $r\ge2$. Let $\gamma_1,\dots,\gamma_r\in\cO_{K,T}^\times$ be pairwise distinct and torsion-free, and put $\kappa:=\min_{1\le i<j\le r}h(\gamma_i/\gamma_j)>0$. Let $R_1,\dots,R_r\in\cO_{K,T}[X]\setminus\{0\}$ have degrees at most $E$ and affine coefficient heights at most $H$. Then every integer $n\in\N$ satisfying $\sum_{j=1}^r R_j(n)\gamma_j^n=0$ obeys $n\le\NPE(r,E,H;d_K,L_T,\kappa)$.
\end{lemma}

\begin{proof}
We induct on $r\ge2$. Assume $\sum_{j=1}^r R_j(n)\gamma_j^n=0$. If $n\le 1+e^{2d_K H}$ the bound is immediate, so assume $n>1+e^{2d_K H}$; then $R_j(n)\ne0$ for all $j$ by Lemma~\ref{lem:elem}(3).

For $r=2$, we have $(\gamma_1/\gamma_2)^n=-R_2(n)/R_1(n)$, so Proposition~\ref{prop:heights} and Lemma~\ref{lem:elem}(3) give
\[
  \kappa n\le n\,h(\gamma_1/\gamma_2)=h\!\left(-\frac{R_2(n)}{R_1(n)}\right)\le h(R_1(n))+h(R_2(n))\le 2\bigl(\log(E+1)+H\bigr)+2E\log(n+1),
\]
and Lemma~\ref{lem:elem}(4) yields $n\le\NPE(2,E,H;d_K,L_T,\kappa)$.

Now let $r\ge3$ and assume the claim holds for all lengths $2\le r'\le r-1$. If some nonempty proper subset $I\subsetneq\{1,\dots,r\}$ satisfies $\sum_{j\in I}R_j(n)\gamma_j^n=0$, then $|I|\ge2$ and the induction hypothesis together with monotonicity of $\NPE$ (including non-increase in $\kappa$) gives $n\le\NPE(|I|,E,H;d_K,L_T,\kappa)\le\NPE(r-1,E,H_{\mathrm{next}};d_K,L_T,\kappa)$.

Assume therefore that no proper nonempty subsum vanishes. Dividing by $\gamma_r^n\ne0$ and setting $\delta_j=\gamma_j/\gamma_r\in\cO_{K,T}^\times$ ($1\le j\le r-1$), form
\[
  \mathbf u_n:=\bigl(R_1(n)\delta_1^n,\dots,R_{r-1}(n)\delta_{r-1}^n\bigr)\in\cO_{K,T}^{r-1}\setminus\{0\}.
\]
Consider the $R=r$ linear forms $L_j(X)=X_j$ ($1\le j\le r-1$) and $L_r(X)=X_1+\dots+X_{r-1}$ in $r-1$ variables, which satisfy $H(L)=0$. At each place $u\in M_K^\infty\cup T$, pick $j_u\in\{1,\dots,r-1\}$ with $|u_{n,j_u}|_u=\|\mathbf u_n\|_u$ and take the frame $\{L_j:j\ne j_u\}\cup\{L_r\}$ (determinant $\pm1$). Since $L_r\cdot\mathbf u_n=-R_r(n)$, the local product at each $u\in M_K^\infty\cup T$ equals $|R_r(n)|_u\prod_{j=1}^{r-1}|R_j(n)\delta_j^n|_u/\|\mathbf u_n\|_u^r$. Multiplying over $u\in M_K^\infty\cup T$ with exponents $\varepsilon_u$, since $\mathbf u_n\in\cO_{K,T}^{r-1}$ has $\|\mathbf u_n\|_v\le1$ for $v\notin T$, the denominator is at least $H_K(\mathbf u_n)^r=\exp(r d_K h(\mathbf u_n))$; since $\delta_j\in\cO_{K,T}^\times$, the $\delta_j^n$ factors multiply to $1$; and Lemma~\ref{lem:elem}(3) bounds each of the $r$ polynomial products by $(E+1)^{d_K}(n+1)^{d_K E}e^{d_K H}$. Thus
\[
  \Lambda(L,T,f;\mathbf u_n)\le\exp\!\Bigl(r d_K\bigl(\log(E+1)+E\log(n+1)+H\bigr)-r d_K h(\mathbf u_n)\Bigr).
\]
Comparing the first two coordinates of $\mathbf u_n$ (as $r-1\ge2$) gives
\[
  h(\mathbf u_n)\ge h\!\left(\frac{R_1(n)\delta_1^n}{R_2(n)\delta_2^n}\right)\ge\kappa n-2\bigl(\log(E+1)+E\log(n+1)+H\bigr).
\]
If $n>\frac{2A_{\mathrm{step}}}{\kappa}+\frac{2B_{\mathrm{step}}}{\kappa}\log(1+\frac{2B_{\mathrm{step}}}{\kappa})+1$, then Lemma~\ref{lem:elem}(4) gives $\kappa n>A_{\mathrm{step}}+B_{\mathrm{step}}\log(n+1)$, hence
\[
  h(\mathbf u_n)>2r\bigl(\log(E+1)+E\log(n+1)+H\bigr)+\Csub(r-1,r,d_K,1)L_T.
\]
Thus both $\Lambda(L,T,f;\mathbf u_n)\le\exp\bigl(-((r-1)+\frac12)d_K h(\mathbf u_n)\bigr)$ and $h(\mathbf u_n)>\Csub(r-1,r,d_K,1)L_T$ hold. Theorem~\ref{thm:subspace} (with rank $r-1$, $R=r$, $t=1$, $H(L)=0$) outputs $\by\in K^{r-1}\setminus\{0\}$ with $\by\cdot\mathbf u_n=0$ and $h(\by)\le 4^{r-1}r^2$. By Lemma~\ref{lem:elem}(2), clearing denominators yields $\by'\in\cO_K^{r-1}\setminus\{0\}$ with $h(1,\by')\le((r-2)d_K+1)4^{r-1}r^2$ and
\[
  \sum_{j\in J}\bigl(y'_j R_j(n)\bigr)\gamma_j^n=0,\qquad J:=\{j\in\{1,\dots,r-1\}:y'_j\ne0\}.
\]
Here $2\le|J|\le r-1$, every $y'_j R_j\in\cO_{K,T}[X]\setminus\{0\}$ (leaving $T$ unchanged) has degree at most $E$ and coefficient height at most $H+h(1,\by')\le H_{\mathrm{next}}$. The induction hypothesis gives $n\le\NPE(|J|,E,H_{\mathrm{next}};d_K,L_T,\kappa)\le\NPE(r-1,E,H_{\mathrm{next}};d_K,L_T,\kappa)$, completing the induction.
\end{proof}

\section{Effective Loxton--van der Poorten Growth}\label{sec:growth}

In this section we prove Theorem~\ref{thm:lvdp} (illustrated in Figure~\ref{fig:growth}).

\begin{figure}[t]
\centering
\begin{tikzpicture}[font=\footnotesize, >=Stealth]
\begin{scope}[xshift=0cm]
  \draw[rounded corners=3pt, draw=slate!55, line width=0.55pt, fill=white]
    (-1.32,-1.08) rectangle (6.62,5.38);
  \node[font=\footnotesize\bfseries, text=slate!95!black, anchor=west] at (-1.08,5.00)
    {(a) Exact growth: $G(n) = 2\cdot 2^n\cos(n\theta) + 1$};
  \node[font=\scriptsize, text=slate!80, anchor=west] at (-1.08,4.66)
    {$e^{i\theta} = (3+4i)/5$, $M_\infty = 2$, $\log M_\infty = \log 2 \approx 0.693$};
  \def\xs{0.162}
  \def\ys{3.80}
  \foreach \yv/\yl in {0.2/0.2, 0.4/0.4, 0.6/0.6, 0.8/0.8}{
    \draw[slate!16, line width=0.35pt] (0,{\yv*\ys}) -- (6.15,{\yv*\ys});
    \draw[slate!60, line width=0.45pt] (0,{\yv*\ys}) -- (-0.08,{\yv*\ys});
    \node[font=\scriptsize, text=slate!85, anchor=east] at (-0.12,{\yv*\ys}) {\yl};
  }
  \draw[slate!60, line width=0.45pt] (0,0) -- (-0.08,0);
  \node[font=\scriptsize, text=slate!85, anchor=east] at (-0.12,0) {$0$};
  \draw[slate!85, line width=0.7pt, ->] (0,0) -- (6.32,0);
  \draw[slate!85, line width=0.7pt, ->] (0,0) -- (0,4.15);
  \foreach \nv in {5, 10, 15, 20, 25, 30, 35}{
    \draw[slate!60, line width=0.45pt] ({\nv*\xs},0) -- ({\nv*\xs},-0.08);
    \node[font=\scriptsize, text=slate!85, anchor=north] at ({\nv*\xs},-0.10) {\nv};
  }
  \node[font=\scriptsize, text=slate!90, anchor=north] at (3.08,-0.48) {index $n$};
  \node[font=\scriptsize, text=slate!90, rotate=90, anchor=south] at (-0.64,2.05)
    {$\frac{1}{n}\log|G(n)|$};
  \draw[navy!85, dashed, line width=0.95pt] (0,{0.6931*\ys}) -- (6.18,{0.6931*\ys});
  \node[font=\scriptsize\bfseries, text=navy, fill=white, inner sep=1pt, anchor=south east]
    at (6.30,{0.6931*\ys+0.56}) {$\log M_\infty = \log 2$};
  \draw[navy!80, line width=0.5pt, ->]
    (5.95,{0.6931*\ys+0.55}) -- (5.95,{0.6931*\ys+0.05});
  \draw[slate!55, line width=0.55pt]
    (2*\xs, 0.1076*\ys) -- (3*\xs, 0.8791*\ys) -- (4*\xs, 0.8144*\ys) --
    (5*\xs, 0.2698*\ys) -- (6*\xs, 0.7629*\ys) -- (7*\xs, 0.7896*\ys) --
    (8*\xs, 0.6725*\ys) -- (9*\xs, 0.6865*\ys) -- (10*\xs, 0.7613*\ys) --
    (11*\xs, 0.7255*\ys) -- (12*\xs, 0.5820*\ys) -- (13*\xs, 0.7359*\ys) --
    (14*\xs, 0.7363*\ys) -- (15*\xs, 0.6401*\ys) -- (16*\xs, 0.7090*\ys) --
    (17*\xs, 0.7338*\ys) -- (18*\xs, 0.6989*\ys) -- (19*\xs, 0.6718*\ys) --
    (20*\xs, 0.7255*\ys) -- (21*\xs, 0.7162*\ys) -- (22*\xs, 0.5465*\ys) --
    (23*\xs, 0.7129*\ys) -- (24*\xs, 0.7206*\ys) -- (25*\xs, 0.6812*\ys) --
    (26*\xs, 0.6947*\ys) -- (27*\xs, 0.7186*\ys) -- (28*\xs, 0.7038*\ys) --
    (29*\xs, 0.6592*\ys) -- (30*\xs, 0.7127*\ys) -- (31*\xs, 0.7118*\ys) --
    (32*\xs, 0.6596*\ys) -- (33*\xs, 0.7027*\ys) -- (34*\xs, 0.7133*\ys) --
    (35*\xs, 0.6935*\ys);
  \foreach \nv/\yv in {
    3/0.8791, 4/0.8144, 6/0.7629, 7/0.7896, 8/0.6725, 9/0.6865,
    10/0.7613, 11/0.7255, 12/0.5820, 13/0.7359, 14/0.7363, 15/0.6401, 16/0.7090,
    17/0.7338, 18/0.6989, 19/0.6718, 20/0.7255, 21/0.7162, 23/0.7129,
    24/0.7206, 25/0.6812, 26/0.6947, 27/0.7186, 28/0.7038, 29/0.6592,
    30/0.7127, 31/0.7118, 32/0.6596, 33/0.7027, 34/0.7133, 35/0.6935}{
    \fill[navy!85] (\nv*\xs, \yv*\ys) circle (1.55pt);
  }
  \foreach \nv/\yv in {2/0.1076, 5/0.2698, 22/0.5465}{
    \fill[failred!90!black] (\nv*\xs, \yv*\ys)
      +(0,3.1pt) -- +(3.1pt,0) -- +(0,-3.1pt) -- +(-3.1pt,0) -- cycle;
  }
  \node[font=\scriptsize, text=failred!90!black, fill=white, inner sep=0.8pt, anchor=west]
    at ({2*\xs+0.16}, {0.1076*\ys}) {$n=2$};
  \node[font=\scriptsize, text=failred!90!black, fill=white, inner sep=0.8pt, anchor=west]
    at ({5*\xs+0.16}, {0.2698*\ys-0.02}) {$n=5$ ($\cos 5\theta \approx -0.076$)};
  \node[font=\scriptsize, text=failred!90!black, anchor=center]
    at ({24.5*\xs}, {0.460*\ys}) {$n=22$ ($\cos 22\theta \approx 0.020$)};
  \draw[failred!80, line width=0.5pt]
    ({22*\xs}, {0.5465*\ys-0.11}) -- ({22*\xs}, {0.460*\ys+0.14});
\end{scope}
\begin{scope}[xshift=8.08cm]
  \draw[rounded corners=3pt, draw=newgreen!70, line width=0.75pt, fill=white]
    (-1.02,-1.08) rectangle (6.88,5.38);
  \node[font=\footnotesize\bfseries, text=newgreen!85!black, anchor=west] at (-0.78,5.00)
    {(b) Effective growth corridor (Theorem~\ref{thm:lvdp})};
  \node[font=\scriptsize, text=slate!80, anchor=west] at (-0.78,4.66)
    {Any $K$, polynomial $Q_j(n)$, arch.\ or non-arch.\ place $u$};
  \fill[slate!8] (0,0) rectangle (1.22,3.60);
  \fill[pattern={Lines[angle=45,distance=4.8pt,line width=0.45pt]},
        pattern color=slate!32] (0,0) rectangle (1.22,3.60);
  \fill[priorgreen!62]
    (1.22,1.65) -- (2.20,1.65) --
    plot[domain=2.20:6.32, samples=40] (\x, {3.18 - 1.53*exp(-0.55*(\x-2.20))})
    -- (6.32,3.60) -- (1.22,3.60) -- cycle;
  \draw[slate!85, line width=0.7pt, ->] (0,0) -- (6.52,0);
  \draw[slate!85, line width=0.7pt, ->] (0,0) -- (0,4.15);
  \node[font=\scriptsize, text=slate!90, anchor=north] at (3.25,-0.48) {index $n$ (asymptotic scale)};
  \node[font=\scriptsize, text=slate!90, rotate=90, anchor=south] at (-0.42,2.05)
    {$\frac{1}{n}\log|G(n)|_u$};
  \draw[navy!90!black, dashed, line width=0.95pt] (0,3.18) -- (6.36,3.18);
  \node[font=\scriptsize\bfseries, text=navy, fill=white, inner sep=1pt, anchor=south west]
    at (0.08,3.24) {$\log M_u$};
  \draw[gold!95!black, dash dot, line width=1.1pt] (1.22,1.65) -- (6.36,1.65);
  \node[font=\scriptsize\bfseries, text=gold!85!black, fill=white, inner sep=1pt, anchor=west]
    at (2.55,1.24) {fixed-$\delta$: $\log M_u - \delta$};
  \draw[gold!85!black, line width=0.5pt, ->] (3.45,1.40) -- (3.45,1.62);
  \draw[gold!90!black, densely dashed, line width=1.0pt] (1.22,0) -- (1.22,3.60);
  \node[font=\scriptsize\bfseries, text=gold!85!black, anchor=north] at (1.22,-0.07)
    {$N_{\mathrm{lb}}(\delta)$};
  \draw[newgreen!85!black, line width=1.25pt] (2.20,0) -- (2.20,3.60);
  \node[font=\scriptsize\bfseries, text=newgreen!85!black, anchor=north] at (2.20,-0.07)
    {$N_0$};
  \draw[newgreen!90!black, line width=1.60pt]
    plot[domain=2.20:6.32, samples=50] (\x, {3.18 - 1.53*exp(-0.55*(\x-2.20))});
  \node[font=\scriptsize\bfseries, text=newgreen!85!black, fill=white,
        inner sep=1.2pt, anchor=north west] at (3.20,2.32)
    {$\log M_u - A\,\frac{(\log\log n)^{7/6}}{(\log n)^{1/6}}$};
  \draw[newgreen!85!black, line width=0.55pt, ->]
    (4.65,2.34) -- (4.65,{3.18 - 1.53*exp(-0.55*(4.65-2.20))-0.06});
  \node[font=\scriptsize\bfseries, text=failred!90!black, anchor=center]
    at (4.40,0.68) {EXCLUDED (Thm.~\ref{thm:lvdp})};
  \node[font=\scriptsize, text=slate!80, anchor=center]
    at (4.40,0.32) {no dips past $N_{\mathrm{lb}}$ / $N_0$};
  \node[font=\scriptsize\bfseries, text=slate!90, fill=white, inner sep=1.5pt, align=center]
    at (0.61,1.05) {finite\\dips};
\end{scope}
\end{tikzpicture}
\caption{Effective Loxton--van der Poorten growth (Theorem~\ref{thm:lvdp}). Left: exact normalized logarithmic growth $\frac{1}{n}\log|G(n)|$ for the non-degenerate recurrence $G(n) = 2\cdot 2^n\cos(n\theta)+1$ ($e^{i\theta}=(3+4i)/5$, $M_\infty=2$), showing sparse near-cancellation dips (diamonds) below $\log 2$. Right (schematic): for an arbitrary non-degenerate polynomial-exponential recurrence over $K$ and any archimedean or non-archimedean place $u$, Theorem~\ref{thm:lvdp} excludes cancellation dips below $\log M_u - \delta$ for $n > N_{\mathrm{lb}}(\delta)$ and below the place-uniform sub-exponential envelope $\log M_u - A(\log\log n)^{7/6}/(\log n)^{1/6}$ uniformly across all $u\in M_K^\infty\cup T$ for all $n \ge N_0$.}
\label{fig:growth}
\end{figure}

Let $G(n)=\sum_{j=1}^q Q_j(n)\beta_j^n$ satisfy the hypotheses of Theorem~\ref{thm:lvdp}(1), with $B_\beta=h(\beta_1,\dots,\beta_q)$ and, when $q\ge2$, $\kappa_\beta=\min_{1\le i<j\le q}h(\beta_i/\beta_j)>0$. Fix a place $u\in M_K^\infty\cup T$ and a real $\delta>0$, and set $M_u=\max_{1\le j\le q}|\beta_j|_u>0$. Define the explicit threshold $\Nlb(G,T,u,\delta)$ as follows:
\begin{itemize}
  \item if $q=1$:
  \begin{equation}\label{eq:Nlb-q1}
    \Nlb(G,T,u,\delta):=\max\!\left(1+e^{2d_K H},\;\frac{2d_K}{\varepsilon_u\delta}\bigl(\log(E+1)+H\bigr)+\frac{2d_K E}{\varepsilon_u\delta}\log\!\left(1+\frac{2d_K E}{\varepsilon_u\delta}\right)+1\right);
  \end{equation}
  \item if $q\ge2$: setting $t_u:=\left\lceil\frac{2d_K B_\beta}{\varepsilon_u\delta}\right\rceil\in\N$ and
  \begin{align*}
    A_{\mathrm{lb}}&:=2(q+1)d_K\bigl(\log(E+1)+H\bigr),\qquad B_{\mathrm{lb}}:=2(q+1)d_K E,\\
    A'_{\mathrm{lb}}&:=2\bigl(\log(E+1)+H\bigr)+\Csub(q,q+1,d_K,t_u)L_T,\qquad H_{\mathrm{lb}}:=H+\bigl((q-1)d_K+1\bigr)4^q(q+1)^2,
  \end{align*}
  define
  \begin{multline}\label{eq:Nlb-q2}
    \Nlb(G,T,u,\delta):=\max\!\Biggl(1+e^{2d_K H},\;\frac{4A_{\mathrm{lb}}}{\varepsilon_u\delta}+\frac{4B_{\mathrm{lb}}}{\varepsilon_u\delta}\log\!\left(1+\frac{4B_{\mathrm{lb}}}{\varepsilon_u\delta}\right)+1,\\
    \frac{2A'_{\mathrm{lb}}}{\kappa_\beta}+\frac{4E}{\kappa_\beta}\log\!\left(1+\frac{4E}{\kappa_\beta}\right)+1,\;\NPE\bigl(q,E,H_{\mathrm{lb}};d_K,L_T,\kappa_\beta\bigr)\Biggr).
  \end{multline}
\end{itemize}

\begin{proof}[Proof of Theorem~\ref{thm:lvdp}(1)]
Let $n>\Nlb(G,T,u,\delta)$ and suppose for contradiction that $|G(n)|_u<M_u^n e^{-\delta n}$. Since $n>1+e^{2d_K H}$, we have $Q_j(n)\ne0$ for every $j=1,\dots,q$ by Lemma~\ref{lem:elem}(3).

If $q=1$, then $G(n)=Q_1(n)\beta_1^n$ and $M_u=|\beta_1|_u$, so $|Q_1(n)|_u<e^{-\delta n}$, whence $|Q_1(n)|_u^{-\varepsilon_u}>e^{\varepsilon_u\delta n}$. By Lemma~\ref{lem:elem}(3), $\varepsilon_u\delta n<d_K(\log(E+1)+H)+d_K E\log(n+1)$, contradicting $n>\Nlb$ via Lemma~\ref{lem:elem}(4).

Assume now that $q\ge2$. Pick $j_0\in\{1,\dots,q\}$ with $|\beta_{j_0}|_u=M_u$ and set
\[
  \mathbf w_n:=\bigl(Q_1(n)\beta_1^n,\dots,Q_q(n)\beta_q^n\bigr)\in\cO_{K,T}^q\setminus\{0\}.
\]
Consider the $R=q+1$ linear forms $L_j(X)=X_j$ ($1\le j\le q$) and $L_{q+1}(X)=X_1+\dots+X_q$ ($H(L)=0$). At place $u$, take the frame $\{L_j:j\ne j_0\}\cup\{L_{q+1}\}$; at every other $u'\in(M_K^\infty\cup T)\setminus\{u\}$, take the coordinate frame $\{L_1,\dots,L_q\}$. Since $\mathbf w_n\in\cO_{K,T}^q$, the denominator of $\Lambda(L,T,f;\mathbf w_n)$ is at least $H_K(\mathbf w_n)^q=\exp(q d_K h(\mathbf w_n))$. Since $\beta_j\in\cO_{K,T}^\times$ and $|G(n)|_u<M_u^n e^{-\delta n}=|\beta_{j_0}^n|_u e^{-\delta n}$, the numerator is strictly less than
\[
  e^{-\varepsilon_u\delta n}\,|Q_{j_0}(n)|_u^{-\varepsilon_u}\prod_{j=1}^q\prod_{u'\in M_K^\infty\cup T}|Q_j(n)|_{u'}^{\varepsilon_{u'}}.
\]
Applying Lemma~\ref{lem:elem}(3) to $|Q_{j_0}(n)|_u^{-\varepsilon_u}$ and to each of the $q$ products gives
\[
  \Lambda(L,T,f;\mathbf w_n)\le\exp\!\Bigl((q+1)d_K\bigl(\log(E+1)+E\log(n+1)+H\bigr)-\varepsilon_u\delta n-q d_K h(\mathbf w_n)\Bigr).
\]
We bound $h(\mathbf w_n)$ from both sides:
\begin{itemize}
  \item \emph{Upper bound:} At every $v\in M_K$, $\|\mathbf w_n\|_v\le\|(1,Q_1(n),\dots,Q_q(n))\|_v\cdot\|(\beta_1^n,\dots,\beta_q^n)\|_v$, so Proposition~\ref{prop:heights} and Lemma~\ref{lem:elem}(3) yield $h(\mathbf w_n)\le q(\log(E+1)+E\log(n+1)+H)+n B_\beta$. Since $t_u=\lceil 2d_K B_\beta/(\varepsilon_u\delta)\rceil$, we have $\frac{d_K}{t_u+1}B_\beta\le\frac12\varepsilon_u\delta$, whence
  \[
    \frac{d_K}{t_u+1}h(\mathbf w_n)+(q+1)d_K\bigl(\log(E+1)+E\log(n+1)+H\bigr)\le\frac12\varepsilon_u\delta n+A_{\mathrm{lb}}+B_{\mathrm{lb}}\log(n+1).
  \]
  Because $n$ exceeds the second branch of~\eqref{eq:Nlb-q2}, Lemma~\ref{lem:elem}(4) gives $A_{\mathrm{lb}}+B_{\mathrm{lb}}\log(n+1)<\frac12\varepsilon_u\delta n$, so $\Lambda(L,T,f;\mathbf w_n)\le\exp\bigl(-(q+\frac{1}{t_u+1})d_K h(\mathbf w_n)\bigr)$.
  \item \emph{Lower bound:} Comparing the first two coordinates of $\mathbf w_n$ gives $h(\mathbf w_n)\ge\kappa_\beta n-2(\log(E+1)+E\log(n+1)+H)$. Because $n$ exceeds the third branch of~\eqref{eq:Nlb-q2}, Lemma~\ref{lem:elem}(4) gives $h(\mathbf w_n)>\Csub(q,q+1,d_K,t_u)L_T$.
\end{itemize}
Theorem~\ref{thm:subspace} (with $r=q$, $R=q+1$, $t=t_u$, $H(L)=0$) therefore outputs $\by\in K^q\setminus\{0\}$ with $\by\cdot\mathbf w_n=0$ and $h(\by)\le 4^q(q+1)^2$. Clearing denominators via Lemma~\ref{lem:elem}(2) produces $\by'\in\cO_K^q\setminus\{0\}$ with $h(1,\by')\le((q-1)d_K+1)4^q(q+1)^2$ such that $\sum_{y'_j\ne0}(y'_j Q_j(n))\beta_j^n=0$, a vanishing sum of $q'\in\{2,\dots,q\}$ torsion-free polynomial-exponential terms in $\cO_{K,T}[X]$ of degree at most $E$ and coefficient height at most $H_{\mathrm{lb}}$. Lemma~\ref{lem:pe} then forces $n\le\NPE(q',E,H_{\mathrm{lb}};d_K,L_T,\kappa_\beta)\le\Nlb(G,T,u,\delta)$, a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:lvdp}(2)]
When $q=1$, for every $n>1+e^{2d_K H}$ and every $u\in M_K^\infty\cup T$, Lemma~\ref{lem:elem}(3) gives $|Q_1(n)|_u\ge(E+1)^{-d_K/\varepsilon_u}(n+1)^{-d_K E/\varepsilon_u}e^{-d_K H/\varepsilon_u}\ge(E+1)^{-d_K}(n+1)^{-d_K E}e^{-d_K H}$, proving the stated polynomial bound. Taking $A=1$ and
\[
  N_0(G,T):=\max\!\Bigl(16,\;\lfloor 1+e^{2d_K H}\rfloor+1,\;\bigl\lceil\bigl(d_K(\log(E+1)+H)+2d_K E\bigr)^4\bigr\rceil\Bigr),
\]
for every $n\ge N_0$ we have $\log\log n>1$, $\log(n+1)<2n^{1/4}$, and $n/(\log n)^{1/6}>n^{1/2}$, whence $d_K(\log(E+1)+E\log(n+1)+H)\le n^{1/2}<n(\log\log n)^{7/6}/(\log n)^{1/6}$, giving the sub-exponential bound for $q=1$ as well.

Assume now that $q\ge2$ and $\delta\in(0,1]$. Put $E_0:=(32(q+1))^{3q+70}(d_K+1)^7$ and $B_0:=2(d_K B_\beta+1)>2$. Since $\varepsilon_u\ge1$ and $\delta\le1$, we have
\[
  t_u+1<\frac{2d_K B_\beta}{\varepsilon_u\delta}+2\le\frac{2(d_K B_\beta+1)}{\delta}=\frac{B_0}{\delta}.
\]
Since $2(d_K+1)B_0>8>e$, we have $\frac{1}{\log2}<\log_2(2(d_K+1)B_0)$, whence
\[
  \lfloor\log_2((d_K+1)(t_u+1))\rfloor+1\le\log_2\bigl(2(d_K+1)B_0\bigr)+\frac{\log(1/\delta)}{\log2}\le\log_2\bigl(2(d_K+1)B_0\bigr)\bigl(1+\log(1/\delta)\bigr).
\]
Setting
\[
  K_1:=(\log 2)\,E_0\,B_0^6\,\bigl(\log_2(2(d_K+1)B_0)\bigr)^7>10^{150},
\]
which depends only on $(q,d_K,B_\beta)$ and is completely independent of $u$, we obtain $\log\Csub(q,q+1,d_K,t_u)\le K_1\delta^{-6}(1+\log(1/\delta))^7$.

We now bound all four branches $T_1,T_2(\delta),T_3(\delta),T_4$ of~\eqref{eq:Nlb-q2} uniformly in $u\in M_K^\infty\cup T$:
\begin{itemize}
  \item $T_1=1+e^{2d_K H}$ and $T_4=\NPE(q,E,H_{\mathrm{lb}};d_K,L_T,\kappa_\beta)$ are independent of both $\delta$ and $u$ (crucially, $H_{\mathrm{lb}}$ has no $t_u$-dependence).
  \item For $T_3(\delta)$, since $\Csub\ge2>1$,
  \[
    T_3(\delta)\le\Csub(q,q+1,d_K,t_u)\left(\frac{2L_T+4(\log(E+1)+H)}{\kappa_\beta}+\frac{4E}{\kappa_\beta}\log\!\left(1+\frac{4E}{\kappa_\beta}\right)+1\right).
  \]
  \item For $T_2(\delta)$, using $\varepsilon_u\ge1$ and $1+\frac{4B_{\mathrm{lb}}}{\varepsilon_u\delta}\le\frac{1+4B_{\mathrm{lb}}}{\delta}$,
  \[
    T_2(\delta)\le\frac{1+\log(1/\delta)}{\delta}\Bigl(4A_{\mathrm{lb}}+1+4B_{\mathrm{lb}}\bigl(1+\log(1+4B_{\mathrm{lb}})\bigr)\Bigr),
  \]
  and $\log\frac{1+\log(1/\delta)}{\delta}\le 2\log(1/\delta)\le K_1\delta^{-6}(1+\log(1/\delta))^7$.
\end{itemize}
Putting
\begin{multline*}
  K_2:=\max\!\Biggl(\log(1+e^{2d_K H}),\;\log\!\bigl(4A_{\mathrm{lb}}+1+4B_{\mathrm{lb}}(1+\log(1+4B_{\mathrm{lb}}))\bigr),\\
  \log\!\left(\frac{2L_T+4(\log(E+1)+H)}{\kappa_\beta}+\frac{4E}{\kappa_\beta}\log\!\left(1+\frac{4E}{\kappa_\beta}\right)+1\right),\;\log\NPE(q,E,H_{\mathrm{lb}};d_K,L_T,\kappa_\beta)\Biggr),
\end{multline*}
we obtain for every $\delta\in(0,1]$ and every $u\in M_K^\infty\cup T$ the uniform bound
\begin{equation}\label{eq:logNlb-unif}
  \log\Nlb(G,T,u,\delta)\le K_1\,\delta^{-6}\bigl(1+\log(1/\delta)\bigr)^7+K_2.
\end{equation}
Now set
\[
  A:=(2K_1)^{1/6}>1,\qquad N_0(G,T):=\left\lceil\exp\!\Bigl(\max\bigl(7^{14}A^{12},\;2K_2+1\bigr)\Bigr)\right\rceil,
\]
both independent of $u$. Let $n\ge N_0(G,T)$ and write $x=\log n\ge\max(7^{14}A^{12},2K_2+1)$. Since $A>1$, $x\ge 7^{14}>e^7$, so $\log x>7>1$. Applying $\log s<s/2$ to $s=x^{1/14}$ gives $\log x<7x^{1/14}$, hence $(\log x)^7<7^7 x^{1/2}$ and $A^6(\log x)^7<7^7 A^6 x^{1/2}\le x$. Thus
\[
  0<\delta(n):=A\,\frac{(\log x)^{7/6}}{x^{1/6}}<1.
\]
Since $A>1$ and $\log x>1$, we have $1<1/\delta(n)<x^{1/6}$, so $1+\log(1/\delta(n))<1+\frac16\log x<\log x$ (as $\log x>7>\frac65$). Substituting $\delta=\delta(n)\in(0,1)$ into~\eqref{eq:logNlb-unif} yields, for every $u\in M_K^\infty\cup T$,
\[
  \log\Nlb(G,T,u,\delta(n))<K_1\cdot\frac{x}{A^6(\log x)^7}\cdot(\log x)^7+K_2=\frac12 x+K_2<x=\log n.
\]
Therefore $n>\Nlb(G,T,u,\delta(n))$, and Part~(1) yields
\[
  |G(n)|_u\ge M_u^n\exp\!\left(-A\,n\,\frac{(\log\log n)^{7/6}}{(\log n)^{1/6}}\right)>0.
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:lvdp}(3)]
Let $G(n)$ be a non-degenerate linear recurrence over $K$ with characteristic polynomial $P_G(X)\in K[X]$ having $q\ge1$ distinct nonzero roots $\beta_1,\dots,\beta_q$ (if $0$ is a root of multiplicity $m_0$, discarding it affects only $n<m_0$, which is absorbed by taking all thresholds $\ge m_0$). Compute the monic squarefree part $P_{\mathrm{sf}}(X):=P_G(X)/\gcd(P_G(X),P'_G(X))\in K[X]$ of degree $q$, and choose $M_0\in\Z_{>0}$ (via Lemma~\ref{lem:elem}(2)) so that $\widetilde P_{\mathrm{sf}}(X):=M_0^q P_{\mathrm{sf}}(X/M_0)\in\cO_K[X]$ is monic and separable ($\disc(\widetilde P_{\mathrm{sf}})\ne0$). The splitting field $L$ of $\widetilde P_{\mathrm{sf}}$ over $K$ has degree $[L:K]\le q!$, and adjoining the roots of $\widetilde P_{\mathrm{sf}}$ sequentially gives an explicit elementary upper bound on $\log|D_L|$ from $\log|D_K|$ and $h(1,\operatorname{coeff}\widetilde P_{\mathrm{sf}})$. Solving the linear Vandermonde--confluent system for the initial values writes $G(n)=\sum_{j=1}^q Q_j(n)\beta_j^n$ over $L$ with explicit coefficient heights and a finite place set $T_L\subset M_L^0$ containing all places of $L$ lying above $T$ as well as the supports of all $\beta_j$ and coefficients of $Q_j$.

For any $u\in M_K^\infty\cup T$ and any $w\in M_L$ above $u$, our product-formula normalization gives $|a|_w=|a|_u$ for $a\in K$ when $u\in M_K^\infty$ (so $n_w=1$), and $|a|_w=|a|_u^{n_w}$ for $a\in K$ when $u\in M_K^0$ with $n_w=[L_w:K_u]\ge1$. Applying Parts~(1) and~(2) to $G(n)$ over $L$ at place $w$ (with $\delta_L=n_w\delta$ in Part~(1)) and taking $n_w$-th roots gives
\begin{gather*}
  |G(n)|_u=|G(n)|_w^{1/n_w}\ge M_{u,L}^n e^{-\delta n},\\
  |G(n)|_u\ge M_{u,L}^n\exp\!\left(-\frac{A_L}{n_w}\,n\,\frac{(\log\log n)^{7/6}}{(\log n)^{1/6}}\right)\ge M_{u,L}^n\exp\!\left(-A_L\,n\,\frac{(\log\log n)^{7/6}}{(\log n)^{1/6}}\right),
\end{gather*}
where $M_{u,L}=\max_j|\beta_j|_{w,K}=\max_j|\beta_j|_w^{1/n_w}$. Finally, if $G$ is degenerate, grouping terms with equal $w_L$-th powers on each residue class $n=w_Lm+r$ ($0\le r<w_L$) yields a non-degenerate recurrence $G_r(m)$ over $L$ by Lemma~\ref{lem:elem}(1); on every class where $G_r\not\equiv0$, applying the non-degenerate result to the surviving nonzero coalesced terms gives $|G(n)|_u=|G_r(m)|_u\ge M_{r,u}^{w_L m}\exp(-\delta_r m)=M_{r,u}^n\cdot M_{r,u}^{-r}\exp(-\delta_r(n-r)/w_L)$ (and similarly for Part~(2)), where $M_{r,u}$ is the maximum of $|\beta_j|_{w,K}$ over those surviving terms. Since $M_{r,u}^{-r}\ge\exp(-w_L d_L B_\beta)$ uniformly over all $u\in M_K^\infty\cup T$ (as $\log|\beta_j|_{w,K}\le d_L h(\beta_j)$), choosing $\delta_r=\frac12 w_L\delta$ and enlarging the threshold to absorb $M_{r,u}^{-r}$ (and adjusting $A_L$ by a factor $2w_L^{1/6}$ for $m=(n-r)/w_L\ge n/(2w_L)$) yields both Parts~(1) and~(2) directly in $n$.
\end{proof}

\section{Effective Sparse Pisot \texorpdfstring{$d$}{d}-th Root Theorem}\label{sec:pisot}

In this section we prove Theorem~\ref{thm:pisot} and justify Remark~\ref{rem:rvdp}.

\begin{proof}[Proof of Theorem~\ref{thm:pisot}]
We proceed in five steps, keeping all constants explicit and the finite place set $T_L$ fixed throughout.

\emph{Step 1: Explicit field parameters, discriminant bound, and residue-class grouping.}
Since $\zeta_d\in L$, the extension $L/K$ is the compositum of the cyclotomic extension $K_1=K(\zeta_d)$ and the Kummer extensions $K_2=K_1(c_1^{1/d})$ and $L=K_2(\alpha_1^{1/d})$, so $L/K$ is Galois of degree $[L:K]\le d^2\varphi(d)\le d^3$, $d_L=[L:\Q]\le d^3 d_K$, and $d\mid w_L=|\mu(L)|\le 2d_L^2$ by Lemma~\ref{lem:elem}(1). Fix a place $w_0\in M_L$ lying above $v_0$.

We record an explicit elementary upper bound $D_L^*\ge\log|D_L|$:
\begin{itemize}
  \item Since $\Phi_d(X)\mid X^d-1$, $\disc(K_1/\Q)$ divides $D_K^{[K_1:K]}d^{d_K d}$, giving $\log|D_{K_1}|\le d\log|D_K|+d_K d\log d$.
  \item By Lemma~\ref{lem:elem}(2) applied to $(1,c_1)\in K^2$, there exists $M_1\in\Z_{>0}$ with $\log M_1\le d_K H_a$ such that $\tilde c_1:=M_1^d c_1\in\cO_K$ satisfies $h(\tilde c_1)\le(d d_K+1)H_a$; then $K_2=K_1(\tilde c_1^{1/d})$. Even if $X^d-\tilde c_1$ is reducible over $K_1$, the minimal polynomial $g\in\cO_{K_1}[X]$ of $\tilde c_1^{1/d}$ divides $X^d-\tilde c_1$ in $\cO_{K_1}[X]$, so $\disc(g)\mid\disc(X^d-\tilde c_1)=\pm d^d\tilde c_1^{d-1}$ in $\cO_{K_1}$, yielding
  \[
    \log|D_{K_2}|\le d\log|D_{K_1}|+d_{K_1}\bigl(d\log d+(d-1)(d d_K+1)H_a\bigr).
  \]
  \item Applying the identical step to $\alpha_1$ for $L=K_2(\alpha_1^{1/d})$ gives $\log|D_L|\le d\log|D_{K_2}|+d_{K_2}(d\log d+(d-1)(d d_K+1)H_a)=:D_L^*$, elementary in $(d,d_K,\log|D_K|,H_a)$.
\end{itemize}
Define $T_L:=\bigl\{v\in M_L^0 : \exists\,i\in\{1,\dots,k\},\; |c_i|_v\ne1 \text{ or } |\alpha_i|_v\ne1\bigr\}\cup(\{w_0\}\cap M_L^0)$. Then $c_1^{1/d}$ and $\beta_1:=\alpha_1^{1/d}$ are automatically $T_L$-units, and Proposition~\ref{prop:heights}(3) yields $Q_{T_L}\le Q_0+\sum_{i=1}^k 2d_L(h(c_i)+h(\alpha_i))\le Q_0+4k d_L H_a$, where $Q_0=\log\Nm\mathfrak p_{w_0}$ if $w_0\in M_L^0$ and $Q_0=0$ if $w_0\in M_L^\infty$ (for $k\ge2$ and $w_0\in M_L^0$, strict dominance $|\alpha_1|_{v_0}>|\alpha_2|_{v_0}$ forces $w_0$ into the root support automatically, so $Q_{T_L}\le 4k d_L H_a$). Set $L_{T_L}:=1+D_L^*+Q_{T_L}\ge 1+\log|D_L|+Q_{T_L}$.

Fix a residue class $r\in\{0,1,\dots,w_L-1\}$ and write $n=w_L m+r$ ($m\in\N$). Grouping any indices $i\in\{2,\dots,k\}$ that share the same $w_L$-th power $\alpha_i^{w_L}$ (and discarding any grouped terms whose combined coefficient vanishes), we obtain
\[
  a_r(m):=a(w_Lm+r)=\sum_{i=1}^{k_r}\tilde c_i\tilde\alpha_i^m \qquad (1\le k_r\le k),
\]
where $\tilde\alpha_1=\alpha_1^{w_L}$, $\tilde c_1=c_1\alpha_1^r\ne0$, and $\tilde\alpha_1,\dots,\tilde\alpha_{k_r}\in\cO_{L,T_L}^\times\cap K^\times$ are pairwise distinct and torsion-free by Lemma~\ref{lem:elem}(1) (applied with the multiple $w_L$ of $w_K$). Because $|\alpha_1|_{v_0}>|\alpha_i|_{v_0}$ for all $i\ge2$, no $\alpha_i$ ($i\ge2$) satisfies $\alpha_i^{w_L}=\alpha_1^{w_L}$, so $\tilde\alpha_1$ remains strictly dominant at $w_0$:
\[
  \tilde\theta:=\max_{2\le i\le k_r}\left|\frac{\tilde\alpha_i}{\tilde\alpha_1}\right|_{w_0}<1 \qquad (\text{when } k_r\ge2).
\]
Furthermore, $\tilde\beta_1:=\beta_1^{w_L}=\alpha_1^{w_L/d}\in K^\times$ (since $d\mid w_L$) and $h(\tilde\alpha_i)\le w_L H_a$. Any coalesced group of $g\le k$ original roots sharing $\alpha_{i_1}^{w_L}$ has the form $\alpha_{i_a}=\zeta_a\alpha_{i_1}$ ($\zeta_a\in\mu(L)$), so $\tilde c=\alpha_{i_1}^r\sum_{a=1}^g c_{i_a}\zeta_a^r$ satisfies, by Proposition~\ref{prop:heights},
\[
  h(\tilde c_i)\le r\,h(\alpha_{i_1})+\log g+\sum_{a=1}^g h(c_{i_a})\le\log k+(w_L-1+k)H_a=:\widetilde H_r.
\]

\emph{Degenerate case $k_r=1$.} Here $a_r(m)=\tilde c_1(\tilde\beta_1^m)^d$ with $\tilde\beta_1\in K^\times$. Hence $a_r(m)\in K^d$ holds if and only if $\tilde c_1\in K^d$ (independently of $m$): either $\tilde c_1=\mu_1^d$ for some $\mu_1\in K^\times$, giving $a_r(m)=(\mu_1\tilde\beta_1^m)^d$ for all $m\in\N$ (with $\tilde s_r=1$, $\tilde\gamma_{r,1}=1$), or $a_r(m)\notin K^d$ for every $m\in\N$. Assume henceforth that $k_r\ge2$.

\emph{Step 2: Exact $w_0$-adic binomial expansion with $w_0$-adic weight-cutoff truncation.}
Put $\tilde\rho_i:=\tilde\alpha_i/\tilde\alpha_1\in\cO_{L,T_L}^\times\cap K^\times$ ($2\le i\le k_r$), so $\tilde\theta=\max_{2\le i\le k_r}|\tilde\rho_i|_{w_0}<1$. Set $u_m:=\sum_{i=2}^{k_r}(\tilde c_i/\tilde c_1)\tilde\rho_i^m\in K$ and
\[
  \gamma_0:=\begin{cases}
    2\sum_{i=2}^{k_r}|\tilde c_i/\tilde c_1|_{w_0} & \text{if } w_0\in M_L^\infty,\\
    \bigl(\max_{2\le i\le k_r}|\tilde c_i/\tilde c_1|_{w_0}\bigr)\cdot |d|_{w_0}^{-1}p_{w_0}^{e_{w_0}f_{w_0}/(p_{w_0}-1)} & \text{if } w_0\in M_L^0,\; w_0\mid p_{w_0},
  \end{cases}
\]
where $e_{w_0}f_{w_0}=[L_{w_0}:\Q_{p_{w_0}}]$, so $|p_{w_0}|_{w_0}=p_{w_0}^{-e_{w_0}f_{w_0}}$. For every integer $m\ge m_0:=\left\lceil\frac{\log(2\gamma_0+2)}{\log(1/\tilde\theta)}\right\rceil+1$:
\begin{itemize}
  \item If $w_0\in M_L^\infty$, then $|u_m|_{w_0}\le\frac12\gamma_0\tilde\theta^m\le\frac12$, and since $|\binom{1/d}{\nu}|\le1$ for all $\nu\ge0$, the binomial series $\sum_{\nu=0}^\infty\binom{1/d}{\nu}u_m^\nu$ converges in $L_{w_0}$ to a $d$-th root of $1+u_m$ with degree-$\ge M$ tail at most $2(\gamma_0/2)^M\tilde\theta^{Mm}$.
  \item If $w_0\in M_L^0$ ($w_0\mid p$), then $\ord_p(\nu!)=\frac{\nu-s_p(\nu)}{p-1}<\frac{\nu}{p-1}$ for $\nu\ge1$ (and $=0$ for $\nu=0$) implies $|\binom{1/d}{\nu}|_{w_0}\le|d|_{w_0}^{-\nu}p^{\nu e_{w_0}f_{w_0}/(p-1)}$, so $|\binom{1/d}{\nu}u_m^\nu|_{w_0}\le(\gamma_0\tilde\theta^m)^\nu\le 2^{-\nu}\to0$, and the binomial series converges in $L_{w_0}$ to a $d$-th root of $1+u_m$ with ultrametric degree-$\ge M$ tail at most $\gamma_0^M\tilde\theta^{Mm}$.
\end{itemize}
For an integer $M\ge2$ chosen explicitly in Step~3, define the $w_0$-adic weight-cutoff multi-index set $\cM_M=\cM_M^{(r)}$ by
\[
  \cM_M:=\left\{\be=(e_2,\dots,e_{k_r})\in\N^{k_r-1} : \prod_{i=2}^{k_r}|\tilde\rho_i|_{w_0}^{e_i}>\tilde\theta^M\right\}.
\]
Every $\be\in\cM_M$ has $|\be|:=\sum_{i=2}^{k_r}e_i<M$, so $|\cM_M|\le\binom{M+k_r-2}{k_r-1}$. Let $\tilde\gamma_1,\dots,\tilde\gamma_{\tilde s}\in\cO_{L,T_L}^\times\cap K^\times$ be the distinct values of $\tilde\brho^{\be}:=\prod_{i=2}^{k_r}\tilde\rho_i^{e_i}$ as $\be$ ranges over $\cM_M$. Because $M\ge2$, both $\be=\mathbf0$ (giving $\tilde\gamma_1=1$) and $\be=\be_{i_*}$ (where $|\tilde\rho_{i_*}|_{w_0}=\tilde\theta$, giving $\tilde\gamma_2=\tilde\rho_{i_*}$) belong to $\cM_M$, so $\tilde s\ge2$. Since each $\tilde\gamma_j$ is a $w_L$-th power in $K^\times$, Lemma~\ref{lem:elem}(1) implies that $\tilde\gamma_1,\dots,\tilde\gamma_{\tilde s}$ are pairwise distinct and torsion-free. Crucially, every kept $\tilde\gamma_j$ obeys $|\tilde\gamma_j|_{w_0}>\tilde\theta^M$, whereas every discarded $\be\notin\cM_M$ obeys $|\tilde\brho^{\be}|_{w_0}\le\tilde\theta^M$, so no discarded monomial collides with any kept $\tilde\gamma_j$ (Figure~\ref{fig:spectrum}; note that membership in $\cM_M$ is decided exactly over $\Q$ via integer powers of norms when $w_0\in M_L^0$ and exact real-algebraic comparison of $|\sigma_{w_0}(\cdot)|^2$ when $w_0\in M_L^\infty$).

\begin{figure}[t]
\centering
\begin{tikzpicture}[font=\footnotesize, >=Stealth]
\begin{scope}[xshift=0cm]
  \draw[rounded corners=3pt, draw=slate!60, line width=0.6pt, fill=white]
    (-1.06,-1.00) rectangle (6.86,5.38);
  \node[font=\footnotesize\bfseries, text=slate!95!black, anchor=west] at (-0.82,5.00)
    {(a) Exponent lattice $(e_2,e_3)$ ($\tilde\rho_2=\frac12$, $\tilde\rho_3=\frac15$)};
  \node[font=\scriptsize, text=slate!90, anchor=west] at (-0.82,4.66)
    {Weight cutoff $e_2 + (\log_2 5)\,e_3 < 3$ vs.\ naive $|\mathbf{e}| < 3$};
  \def\ux{1.56}
  \def\uy{1.46}
  \fill[priorgreen!68] (0.18,0.22) -- ({0.18+3*\ux},0.22) -- (0.18,{0.22+1.2920*\uy}) -- cycle;
  \foreach \i in {0,1,2,3}{
    \draw[slate!18, line width=0.35pt] ({0.18+\i*\ux},0.22) -- ({0.18+\i*\ux},{0.22+2.45*\uy});
  }
  \foreach \j in {0,1,2}{
    \draw[slate!18, line width=0.35pt] (0.18,{0.22+\j*\uy}) -- ({0.18+3.55*\ux},{0.22+\j*\uy});
  }
  \draw[slate!85, line width=0.7pt, ->] (0.18,0.22) -- ({0.18+3.85*\ux},0.22);
  \draw[slate!85, line width=0.7pt, ->] (0.18,0.22) -- (0.18,{0.22+2.65*\uy});
  \foreach \i in {0,1,2,3}{
    \node[font=\scriptsize, text=slate!85, anchor=north] at ({0.18+\i*\ux},0.10) {\i};
  }
  \foreach \j in {0,1,2}{
    \node[font=\scriptsize, text=slate!85, anchor=east] at (0.06,{0.22+\j*\uy}) {\j};
  }
  \node[font=\scriptsize, text=slate!90, anchor=north] at ({0.18+1.95*\ux},-0.40)
    {exponent $e_2$ (for $\tilde\rho_2 = 1/2$)};
  \node[font=\scriptsize, text=slate!90, rotate=90, anchor=south] at (-0.48,{0.22+1.35*\uy})
    {exponent $e_3$ (for $\tilde\rho_3 = 1/5$)};
  \draw[slate!75, dotted, line width=1.05pt]
    ({0.18+3*\ux},0.22) -- ({0.18+0.50*\ux},{0.22+2.50*\uy});
  \node[font=\scriptsize, text=slate!90, fill=white, inner sep=1.2pt, anchor=west]
    at ({0.18+2.10*\ux},{0.22+1.82*\uy}) {naive $|\mathbf{e}|=3$};
  \draw[slate!75, line width=0.45pt, ->]
    ({0.18+2.08*\ux},{0.22+1.82*\uy}) -- ({0.18+1.52*\ux},{0.22+1.52*\uy});
  \draw[failred!90!black, dashed, line width=1.15pt]
    (0.18,{0.22+1.2920*\uy}) -- ({0.18+3*\ux},0.22)
    node[pos=0.61, above=2.5pt, sloped, font=\scriptsize\bfseries, text=failred!90!black,
         fill=white, inner sep=1pt] {$|\tilde{\boldsymbol{\rho}}^{\mathbf{e}}|_{w_0}=\tilde\theta^3=\frac18$};
  \fill[newgreen!90!black] ({0.18+0*\ux},{0.22+0*\uy}) circle (2.7pt);
  \node[font=\scriptsize\bfseries, text=newgreen!85!black, anchor=south west]
    at ({0.18+0.06*\ux},{0.22+0.06*\uy}) {$1$};
  \fill[newgreen!90!black] ({0.18+1*\ux},{0.22+0*\uy}) circle (2.7pt);
  \node[font=\scriptsize\bfseries, text=newgreen!85!black, anchor=south west]
    at ({0.18+1.06*\ux},{0.22+0.06*\uy}) {$\tfrac12$};
  \fill[newgreen!90!black] ({0.18+2*\ux},{0.22+0*\uy}) circle (2.7pt);
  \node[font=\scriptsize\bfseries, text=newgreen!85!black, anchor=south east]
    at ({0.18+1.92*\ux},{0.22+0.06*\uy}) {$\tfrac14$};
  \fill[newgreen!90!black] ({0.18+0*\ux},{0.22+1*\uy}) circle (2.7pt);
  \node[font=\scriptsize\bfseries, text=newgreen!85!black, anchor=north west]
    at ({0.18+0.06*\ux},{0.22+0.90*\uy}) {$\tfrac15 = \tau_{\min}$};
  \draw[failred!90!black, fill=white, line width=1.1pt]
    ({0.18+1*\ux},{0.22+1*\uy}) circle (2.7pt);
  \node[font=\scriptsize, text=failred!90!black, fill=white, inner sep=1pt, anchor=south]
    at ({0.18+0.92*\ux},{0.22+1.16*\uy}) {$(1,1)\mapsto\tfrac1{10}$};
  \draw[failred!90!black, fill=white, line width=1.1pt]
    ({0.18+0*\ux},{0.22+2*\uy}) circle (2.7pt);
  \node[font=\scriptsize, text=failred!90!black, fill=white, inner sep=1pt, anchor=north west]
    at ({0.18+0.08*\ux},{0.22+1.88*\uy}) {$(0,2)\mapsto\tfrac1{25}$};
  \foreach \px/\py in {3/0, 2/1, 1/2}{
    \fill[white] ({0.18+\px*\ux},{0.22+\py*\uy}) +(-3.8pt,-3.2pt) -- +(3.8pt,-3.2pt) -- +(0,4.2pt) -- cycle;
    \fill[slate!95!black] ({0.18+\px*\ux},{0.22+\py*\uy}) +(-2.8pt,-2.3pt) -- +(2.8pt,-2.3pt) -- +(0,3.1pt) -- cycle;
  }
  \node[font=\scriptsize\bfseries, text=slate!90, anchor=south west]
    at ({0.18+3.08*\ux},{0.22+0.04*\uy}) {$\tfrac18$};
\end{scope}
\begin{scope}[xshift=7.70cm]
  \draw[rounded corners=3pt, draw=slate!60, line width=0.6pt, fill=white]
    (-0.40,-1.00) rectangle (7.52,5.38);
  \node[font=\footnotesize\bfseries, text=slate!95!black, anchor=west] at (-0.18,5.00)
    {(b) Exact log-modulus spectrum ($w < 5$)};
  \node[font=\scriptsize, text=slate!90, anchor=west] at (-0.18,4.66)
    {Coordinate $w = -\log_2 |\tilde\gamma|_{w_0}$ (gap $\frac18 < |\tilde\gamma|_{w_0} < \frac15$)};
  \def\ws{1.36}
  \def\ox{0.10}
  \def\ay{2.00}
  \fill[gold!24] ({\ox+2.322*\ws},\ay) rectangle ({\ox+3.000*\ws},3.24);
  \fill[pattern={Lines[angle=45,distance=4.5pt,line width=0.45pt]},
        pattern color=gold!58] ({\ox+2.322*\ws},\ay) rectangle ({\ox+3.000*\ws},3.24);
  \draw[gold!85!black, line width=0.65pt] ({\ox+2.322*\ws},\ay) -- ({\ox+2.322*\ws},3.24);
  \draw[failred!90!black, dashed, line width=1.15pt] ({\ox+3.000*\ws},\ay) -- ({\ox+3.000*\ws},3.24);
  \node[font=\scriptsize\bfseries, text=failred!90!black, anchor=west]
    at ({\ox+3.28*\ws},3.14) {cutoff $\tilde\theta^3 = \frac18$};
  \draw[failred!85!black, line width=0.5pt, ->]
    ({\ox+3.26*\ws},3.14) -- ({\ox+3.04*\ws},3.14);
  \draw[navy!90!black, densely dotted, line width=1.10pt] ({\ox+2.661*\ws},\ay) -- ({\ox+2.661*\ws},3.62);
  \node[font=\scriptsize\bfseries, text=navy, anchor=south]
    at ({\ox+2.661*\ws},3.66) {$\sqrt{\tau_{\min}\tilde\theta^3}$};
  \draw[slate!85, line width=0.75pt, ->] (0.0,\ay) -- (7.12,\ay);
  \foreach \wv in {0, 1, 2, 3, 4}{
    \draw[slate!70, line width=0.5pt] ({\ox+\wv*\ws},\ay) -- ({\ox+\wv*\ws},{\ay-0.11});
    \node[font=\scriptsize, text=slate!85, anchor=north]
      at ({\ox+\wv*\ws},{\ay-0.15}) {\wv};
  }
  \node[font=\scriptsize, text=slate!90, anchor=north] at (3.55,-0.40)
    {log-modulus weight $w = -\log_2 |\tilde\gamma|_{w_0}$};
  \fill[newgreen!90!black] ({\ox+0.000*\ws},\ay) circle (2.7pt);
  \node[font=\scriptsize\bfseries, text=newgreen!85!black, anchor=south] at ({\ox+0.000*\ws},{\ay+0.15}) {$1$};
  \fill[newgreen!90!black] ({\ox+1.000*\ws},\ay) circle (2.7pt);
  \node[font=\scriptsize\bfseries, text=newgreen!85!black, anchor=south] at ({\ox+1.000*\ws},{\ay+0.15}) {$\tfrac12$};
  \fill[newgreen!90!black] ({\ox+2.000*\ws},\ay) circle (2.7pt);
  \node[font=\scriptsize\bfseries, text=newgreen!85!black, anchor=south] at ({\ox+1.88*\ws},{\ay+0.15}) {$\tfrac14$};
  \fill[newgreen!90!black] ({\ox+2.322*\ws},\ay) circle (2.7pt);
  \node[font=\scriptsize\bfseries, text=newgreen!85!black, anchor=south east]
    at ({\ox+2.20*\ws},{\ay+0.62}) {$\tau_{\min}=\tfrac15$};
  \draw[newgreen!80!black, line width=0.45pt, ->]
    ({\ox+2.04*\ws},{\ay+0.64}) -- ({\ox+2.28*\ws},{\ay+0.15});
  \foreach \tw in {3.000, 4.000, 4.322}{
    \fill[white] ({\ox+\tw*\ws},\ay) +(-4.2pt,-3.4pt) -- +(4.2pt,-3.4pt) -- +(0,4.6pt) -- cycle;
    \fill[slate!95!black] ({\ox+\tw*\ws},\ay) +(-3.0pt,-2.3pt) -- +(3.0pt,-2.3pt) -- +(0,3.3pt) -- cycle;
  }
  \draw[failred!90!black, fill=white, line width=1.1pt] ({\ox+3.322*\ws},\ay) circle (2.7pt);
  \node[font=\scriptsize, text=failred!90!black, anchor=south] at ({\ox+3.40*\ws},{\ay+0.16}) {$\tfrac1{10}$};
  \draw[failred!90!black, fill=white, line width=1.1pt] ({\ox+4.644*\ws},\ay) circle (2.7pt);
  \node[font=\scriptsize, text=failred!90!black, anchor=south] at ({\ox+4.644*\ws},{\ay+0.16}) {$\tfrac1{25}$};
  \draw[decorate, decoration={brace, amplitude=3.5pt}, newgreen!85!black, line width=0.65pt]
    ({\ox+0.0*\ws},3.44) -- ({\ox+2.322*\ws},3.44);
  \node[font=\scriptsize\bfseries, text=newgreen!85!black, anchor=south]
    at ({\ox+1.16*\ws},3.58) {kept $\mathcal{M}_3$};
  \draw[newgreen!85!black, line width=1.20pt, <-]
    ({\ox+0.05*\ws},1.14) -- ({\ox+2.64*\ws},1.14);
  \node[font=\scriptsize\bfseries, text=newgreen!85!black, align=center, anchor=north]
    at ({\ox+1.30*\ws},0.98) {Thm.~\ref{thm:lvdp} lower\\[3.5pt]$\ge (\sqrt{\tau_{\min}\tilde\theta^3})^m$};
  \draw[failred!90!black, line width=1.20pt, ->]
    ({\ox+3.02*\ws},1.14) -- ({\ox+4.88*\ws},1.14);
  \node[font=\scriptsize\bfseries, text=failred!90!black, align=center, anchor=north]
    at ({\ox+3.98*\ws},0.98) {Step 2 tail\\[3.5pt]$\le C_{\mathrm{rem}}\,\tilde\theta^{3m}$};
\end{scope}
\end{tikzpicture}
\caption{Exact $w_0$-adic weight-cutoff set $\mathcal{M}_M$ and spectral gap for $\tilde\alpha_1=10,\tilde\alpha_2=5,\tilde\alpha_3=2$ ($\tilde\rho_2=\frac12$, $\tilde\rho_3=\frac15$, $M=3$). Left: the weight cutoff $e_2 + (\log_2 5)e_3 < 3$ keeps $\mathcal{M}_3 = \{(0,0),(1,0),(2,0),(0,1)\}$ (filled circles) and discards the degree-$2$ monomials $(1,1)\mapsto\frac{1}{10}$ and $(0,2)\mapsto\frac{1}{25}$ (hollow circles) that lie below the leading degree-$3$ tail modulus $\tilde\theta^3=\frac18$ (triangles). Right: all monomials with $w=-\log_2|\tilde\gamma|_{w_0}<5$ (including tail triangles at $\frac18,\frac1{16},\frac1{20}$), showing the shaded spectral gap $\frac18 < |\tilde\gamma|_{w_0} < \frac15$ whose geometric midpoint $\sqrt{\tau_{\min}\tilde\theta^3}$ forces exact binomial matching via Theorem~\ref{thm:lvdp}.}
\label{fig:spectrum}
\end{figure}

Collecting coefficients over $\be\in\cM_M$, define
\[
  \lambda_j:=\sum_{\substack{\be\in\cM_M \\ \tilde\brho^{\be}=\tilde\gamma_j}}\binom{1/d}{|\be|}\binom{|\be|}{\be}\prod_{i=2}^{k_r}\left(\frac{\tilde c_i}{\tilde c_1}\right)^{e_i}\in K \qquad (1\le j\le\tilde s).
\]
Fixing a $d$-th root $\eta_r:=\tilde c_1^{1/d}\in L^\times$ and combining the degree-$\ge M$ tail with the finitely many discarded terms having $|\be|<M$ and $\be\notin\cM_M$, for every $m\ge m_0$ and every $y\in K$ with $y^d=a_r(m)$ there exists $\zeta\in\mu_d\subset L$ such that
\begin{equation}\label{eq:pisot-approx}
  \left|y-\zeta\eta_r\sum_{j=1}^{\tilde s}\lambda_j(\tilde\beta_1\tilde\gamma_j)^m\right|_{w_0}\le C_{\mathrm{rem}}(M)\,|\tilde\beta_1|_{w_0}^m\,\tilde\theta^{Mm},
\end{equation}
where $C_{\mathrm{rem}}(M):=|\eta_r|_{w_0}\bigl(2\gamma_0^M+\sum_{|\be|<M,\,\be\notin\cM_M}\bigl|\binom{1/d}{|\be|}\binom{|\be|}{\be}\prod(\tilde c_i/\tilde c_1)^{e_i}\bigr|_{w_0}\bigr)$ is explicit.

\emph{Step 3: Explicit choice of $(M,t)$ and application of Theorem~\ref{thm:subspace}.}
Suppose $m\ge m_0$ and $y_m\in K$ satisfies $y_m^d=a_r(m)$. Since $a_r(m)\in\cO_{L,T_L}$ and $\cO_{L,T_L}$ is integrally closed in $L$, we have $y_m\in\cO_{L,T_L}$. For each $u\in M_L^\infty\cup T_L$, set
\[
  M_u:=\max_{1\le i\le k_r}|\tilde\alpha_i|_u,\qquad C_u:=\begin{cases}\sum_{i=1}^{k_r}|\tilde c_i|_u & \text{if } u\in M_L^\infty,\\ \max_{1\le i\le k_r}|\tilde c_i|_u & \text{if } u\in T_L.\end{cases}
\]
Then $|y_m|_u=|a_r(m)|_u^{1/d}\le C_u^{1/d}M_u^{m/d}$ for every $u\in M_L^\infty\cup T_L$. Define the explicit $M$-independent constants
\begin{align*}
  A_{\mathrm{gr}}&:=\frac1d\sum_{u\in M_L^\infty\cup T_L}\varepsilon_u\log M_u\ge0,\qquad \eta_{w_0}:=\varepsilon_{w_0}\log(1/\tilde\theta)>0,\\
  \Lambda_{\mathrm{ht}}&:=\sum_{i=2}^{k_r}h(\tilde\rho_i)\ge0,\qquad A'_{\mathrm{ht}}:=\frac1{d_L}\sum_{u\in M_L^\infty\cup T_L}\varepsilon_u\log\max\bigl(1,M_u^{1/d},|\tilde\beta_1|_u\bigr)\ge0,
\end{align*}
where $A_{\mathrm{gr}}\ge0$ holds by the product formula on $\tilde\alpha_1\in\cO_{L,T_L}^\times$ since $M_u\ge|\tilde\alpha_1|_u$. Choose
\[
  M:=\max\!\left(2,\;\left\lceil\frac{2A_{\mathrm{gr}}+1}{\eta_{w_0}}\right\rceil+1\right),\qquad t:=\left\lceil\frac{4d_L(A'_{\mathrm{ht}}+M\Lambda_{\mathrm{ht}})}{M\eta_{w_0}}\right\rceil,
\]
so that simultaneously
\begin{equation}\label{eq:pisot-Mt}
  A_{\mathrm{gr}}-M\eta_{w_0}\le-\frac12 M\eta_{w_0},\qquad \frac{d_L}{t+1}\bigl(A'_{\mathrm{ht}}+(M-1)\Lambda_{\mathrm{ht}}\bigr)\le\frac14 M\eta_{w_0}.
\end{equation}
Consider the vector $\bx_m:=\bigl(y_m,(\tilde\beta_1\tilde\gamma_1)^m,\dots,(\tilde\beta_1\tilde\gamma_{\tilde s})^m\bigr)\in\cO_{L,T_L}^{r_0}\setminus\{0\}$ of dimension $r_0:=\tilde s+1\ge3$ over $L$,
and the $R_0=r_0+1$ linear forms $L_j(X)=X_j$ ($0\le j\le\tilde s$) and $L_{r_0}(X)=X_0-\zeta\eta_r\sum_{j=1}^{\tilde s}\lambda_j X_j$, with $H_{\mathrm{form}}:=H(L)=h(1,-\zeta\eta_r\lambda_1,\dots,-\zeta\eta_r\lambda_{\tilde s})=h(1,\eta_r\lambda_1,\dots,\eta_r\lambda_{\tilde s})$ (independent of $\zeta\in\mu_d$ since $|\zeta|_u=1$ at every place $u$) explicitly bounded in terms of $(M,d,k_r,\widetilde H_r)$. At $w_0$, take the frame $\{L_{r_0},L_1,\dots,L_{\tilde s}\}$; at every other $u\in(M_L^\infty\cup T_L)\setminus\{w_0\}$, take $\{L_0,L_1,\dots,L_{\tilde s}\}$ (each determinant is~$1$).

Because $\bx_m\in\cO_{L,T_L}^{r_0}$, the denominator of $\Lambda(L,T_L,f;\bx_m)$ is at least $\exp(r_0 d_L h(\bx_m))$, while the $\tilde s$ coordinate forms multiply to $1$ by the product formula for $\tilde\beta_1\tilde\gamma_j\in\cO_{L,T_L}^\times$. Combining~\eqref{eq:pisot-approx} at $w_0$ (noting $M_{w_0}^{1/d}=|\tilde\beta_1|_{w_0}$) with $|y_m|_u\le C_u^{1/d}M_u^{m/d}$ at $u\ne w_0$ bounds the numerator by $C_{\mathrm{num}}\exp(m(A_{\mathrm{gr}}-M\eta_{w_0}))$, where $C_{\mathrm{num}}:=C_{\mathrm{rem}}(M)^{\varepsilon_{w_0}}\prod_{u\ne w_0}C_u^{\varepsilon_u/d}$. For the height, multiplying local bounds gives $h(\bx_m)\le C_{\mathrm{ht}}+m(A'_{\mathrm{ht}}+(M-1)\Lambda_{\mathrm{ht}})$ with $C_{\mathrm{ht}}:=\frac1{d_L}\sum_u\varepsilon_u\log\max(1,C_u^{1/d})$, while comparing coordinates $j=1$ ($\tilde\beta_1^m$) and $j=2$ ($(\tilde\beta_1\tilde\rho_{i_*})^m$) yields $h(\bx_m)\ge m\,h(\tilde\rho_{i_*})\ge\frac{\eta_{w_0}}{d_L}m$.
Using~\eqref{eq:pisot-Mt} and $L_{T_L}=1+D_L^*+Q_{T_L}\ge 1+\log|D_L|+Q_{T_L}$ (which strengthens the height threshold of Theorem~\ref{thm:subspace} by monotonicity), for every integer $m$ exceeding
\begin{multline*}
  M_{\mathrm{sub}}^{(r)}:=\max\!\Biggl(m_0,\;\left\lceil\frac{4\bigl(\log\max(1,C_{\mathrm{num}})+d_L C_{\mathrm{ht}}/(t+1)\bigr)}{M\eta_{w_0}}\right\rceil,\\
  \left\lceil\frac{d_L}{\eta_{w_0}}\Csub(r_0,r_0+1,d_L,t)\bigl(1+H_{\mathrm{form}}+L_{T_L}\bigr)\right\rceil\Biggr),
\end{multline*}
both hypotheses of Theorem~\ref{thm:subspace} hold. Hence there exists $\bz=(z_0,z_1,\dots,z_{\tilde s})\in L^{r_0}\setminus\{0\}$ with
\begin{equation}\label{eq:pisot-hyp}
  z_0 y_m+\sum_{j=1}^{\tilde s}z_j(\tilde\beta_1\tilde\gamma_j)^m=0 \qquad\text{and}\qquad h(\bz)\le H_{\max}:=4^{r_0}(r_0+1)^2(1+H_{\mathrm{form}}).
\end{equation}

\emph{Step 4: Algebraic descent, Galois descent $L\to K$, and exact binomial matching.}
We split~\eqref{eq:pisot-hyp} according to whether $z_0=0$ or $z_0\ne0$.

\emph{Case A ($z_0=0$).} Dividing by $\tilde\beta_1^m\ne0$ gives $\sum_{j=1}^{\tilde s}z_j\tilde\gamma_j^m=0$. Clearing denominators via Lemma~\ref{lem:elem}(2) yields $\bz'\in\cO_L^{\tilde s}\setminus\{0\}$ with $h(1,\bz')\le((\tilde s-1)d_L+1)H_{\max}=:H'_A$ and at least two nonzero terms. Lemma~\ref{lem:pe} (with $E=0$, $\kappa_A:=\min_{j\ne j'}h(\tilde\gamma_j/\tilde\gamma_{j'})>0$, and $L_{T_L}\ge 1+\log|D_L|+Q_{T_L}$) gives $m\le M_A^{(r)}:=\NPE(\tilde s,0,H'_A;d_L,L_{T_L},\kappa_A)$.

\emph{Case B ($z_0\ne0$).} Put $\mu_j:=-z_j/z_0\in L$ ($1\le j\le\tilde s$), so $h(1,\bmu)=h(\bz)\le H_{\max}$ and $y_m=\sum_{j=1}^{\tilde s}\mu_j(\tilde\beta_1\tilde\gamma_j)^m$. Raising to the $d$-th power and subtracting $a_r(m)$ yields
\begin{equation}\label{eq:pisot-pow}
  \left(\sum_{j=1}^{\tilde s}\mu_j(\tilde\beta_1\tilde\gamma_j)^m\right)^d-\sum_{i=1}^{k_r}\tilde c_i\tilde\alpha_i^m=0.
\end{equation}
Every exponential in~\eqref{eq:pisot-pow} lies in $\cE_r:=\{\tilde\alpha_1\tilde\gamma_{j_1}\cdots\tilde\gamma_{j_d}:1\le j_1,\dots,j_d\le\tilde s\}\cup\{\tilde\alpha_1,\dots,\tilde\alpha_{k_r}\}\subset\cO_{L,T_L}^\times\cap K^\times$, whose distinct elements $\eta_1,\dots,\eta_U$ ($U\le\binom{\tilde s+d-1}{d}+k_r$) are $w_L$-th powers in $K^\times$ and hence torsion-free by Lemma~\ref{lem:elem}(1). Writing~\eqref{eq:pisot-pow} as $\sum_{\nu=1}^U C_\nu(\bmu)\eta_\nu^m=0$, each $C_\nu(\bmu)$ is a sum of at most $\tilde s^d$ products of $d$ coordinates of $\bmu$ plus at most one term $-\tilde c_i$, giving $h(1,C_1(\bmu),\dots,C_U(\bmu))\le d\log(\tilde s+1)+d H_{\max}+k_r\widetilde H_r=:H_B$.
\begin{itemize}
  \item \emph{Subcase B2 (some $C_{\nu_0}(\bmu)\ne0$).} At least two coefficients $C_\nu(\bmu)$ are nonzero because every $\eta_\nu\ne0$. Clearing denominators simultaneously via Lemma~\ref{lem:elem}(2) produces nonzero coefficients in $\cO_{L,T_L}$ of height at most $((U-1)d_L+1)H_B=:H'_B$, and Lemma~\ref{lem:pe} (with $E=0$, $\kappa_B:=\min_{\nu\ne\nu'}h(\eta_\nu/\eta_{\nu'})>0$) yields $m\le M_B^{(r)}:=\NPE(U,0,H'_B;d_L,L_{T_L},\kappa_B)$.
  \item \emph{Subcase B1 ($C_\nu(\bmu)=0$ for all $\nu=1,\dots,U$).} Then $b_r(m'):=\sum_{j=1}^{\tilde s}\mu_j(\tilde\beta_1\tilde\gamma_j)^{m'}$ obeys $b_r(m')^d=a_r(m')$ for every $m'\in\N$.

  \emph{Galois descent ($L\to K$):} Let $\sigma\in\Gal(L/K)$. Since $\tilde\beta_1,\tilde\gamma_j\in K^\times$ are fixed by $\sigma$, we have $\sigma(b_r(m'))^d=\sigma(a_r(m'))=a_r(m')=b_r(m')^d$ for all $m'\in\N$. By the pigeonhole principle, some $\zeta_\sigma\in\mu_d$ satisfies $\sum_{j=1}^{\tilde s}(\sigma(\mu_j)-\zeta_\sigma\mu_j)\tilde\gamma_j^{m'}=0$ for infinitely many $m'\in\N$. Clearing denominators of all $\sigma(\mu_j)-\zeta_\sigma\mu_j$ into $\cO_L$ by a fixed positive integer and applying Lemma~\ref{lem:pe} (with $E=0$) forces $\sigma(\mu_j)=\zeta_\sigma\mu_j$ for all $j$, hence $\sigma(b_r(m'))=\zeta_\sigma b_r(m')$ for all $m'\in\N$. Evaluating at our index $m\ge m_0$ (where $|u_m|_{w_0}\le\frac12$, so $b_r(m)=y_m\in K^\times$ is fixed by $\sigma$) forces $\zeta_\sigma=1$, whence $\mu_j\in K$ for all $j$.

  \emph{Exact matching with $\cM_M$:} By~\eqref{eq:pisot-approx} and $b_r(m')^d=a_r(m')$, some $\zeta_0\in\mu_d$ satisfies
  \[
    \left|\sum_{j=1}^{\tilde s}(\mu_j-\zeta_0\eta_r\lambda_j)\tilde\gamma_j^{m'}\right|_{w_0}\le C_{\mathrm{rem}}(M)\tilde\theta^{Mm'}
  \]
  for infinitely many $m'\ge m_0$. Put $\tau_{\min}:=\min_{1\le j\le\tilde s}|\tilde\gamma_j|_{w_0}>\tilde\theta^M$. If $\mu_j\ne\zeta_0\eta_r\lambda_j$ for some $j$, clear all denominators of $\mu_j-\zeta_0\eta_r\lambda_j$ into $\cO_L$ by a fixed $M'_0\in\Z_{>0}$ and apply Theorem~\ref{thm:lvdp}(1) (with $E=0$ and $\delta:=\frac12\log(\tau_{\min}/\tilde\theta^M)>0$) to $\sum_j M'_0(\mu_j-\zeta_0\eta_r\lambda_j)\tilde\gamma_j^{m'}$: this gives a lower bound at least $(\sqrt{\tau_{\min}\tilde\theta^M})^{m'}$ for all large $m'$, contradicting $|M'_0|_{w_0}C_{\mathrm{rem}}(M)\tilde\theta^{Mm'}$. Hence $\mu_j=\zeta_0\eta_r\lambda_j$ for every $j=1,\dots,\tilde s$. Uniqueness of $b_r(m)$ up to $\mu_d\cap K$ follows identically.
\end{itemize}

\emph{Step 5: Assembly of $\NPisot$ and finite-time decision algorithm.}
Set
\[
  \NPisot:=\max_{0\le r<w_L}\Bigl(w_L\cdot\max\bigl(M_{\mathrm{sub}}^{(r)},\;\lceil M_A^{(r)}\rceil,\;\lceil M_B^{(r)}\rceil\bigr)+r\Bigr)\in\N,
\]
taking the $r$-th term to be $0$ on degenerate classes $k_r=1$ (in Part~(2), any certified integer overestimate from rational enclosures of the logarithms and exponentials may be used, so exact real-to-integer equality is never tested). This proves Part~(1).

For Part~(2), on each residue class $r\in\{0,\dots,w_L-1\}$:
\begin{enumerate}
  \item If $k_r=1$, test directly whether $\tilde c_1=c_1\alpha_1^r\in K^d$ by factoring $X^d-\tilde c_1$ over $K$; if $\tilde c_1=\mu_1^d$ ($\mu_1\in K^\times$), output the progression $b_r(m)=\mu_1\tilde\beta_1^m$, and otherwise class~$r$ has no solutions.
  \item If $k_r\ge2$, compute the finite list $(\lambda_j,\tilde\gamma_j)_{j=1}^{\tilde s}$ from $\cM_M$ and test whether there exists $\zeta_0\in\mu_d$ such that $\mu_j:=\zeta_0\eta_r\lambda_j\in K$ for all $j$ and the finite identity $\bigl(\sum_{j=1}^{\tilde s}\mu_j\tilde\gamma_j^X\bigr)^d=\sum_{i=1}^{k_r}\tilde c_i(\tilde\alpha_i/\tilde\alpha_1)^X$ holds coefficient-by-coefficient on $\tilde\alpha_1^{-1}\cE_r$. If YES, every $n\in w_L\N+r$ satisfies $a(n)=b_r(m)^d\in K^d$ with explicit $b_r(m)=\sum_{j=1}^{\tilde s}\mu_j(\tilde\beta_1\tilde\gamma_j)^m$; if NO, test $a(w_Lm+r)\in K^d$ directly for each $w_Lm+r\le\NPisot$ by factoring $X^d-a(n)$ over $K$. \qedhere
\end{enumerate}
\end{proof}

\begin{proof}[Justification of Remark~\ref{rem:rvdp}]
If $a(n)\in K^d$ holds for every $0\le n\le\NPisot+w_L$, then every residue class $r\in\{0,\dots,w_L-1\}$ contains an integer $n_r\in(\NPisot,\NPisot+w_L]$ with $a(n_r)\in K^d$. By Theorem~\ref{thm:pisot}(1), the algebraic progression case holds on every class~$r$, and interleaving $b(w_Lm+r):=b_r(m)$ produces an explicit linear recurrence over $K$ (with characteristic polynomial dividing $\prod_{r=0}^{w_L-1}\prod_{j=1}^{\tilde s_r}(X^{w_L}-\tilde\beta_1\tilde\gamma_{r,j})\in K[X]$) satisfying $a(n)=b(n)^d$ for all $n\in\N$.
\end{proof}

\section{Effective Sparse Hadamard Quotient Theorem}\label{sec:hadamard}

We now prove Theorem~\ref{thm:hadamard}, establish the $v_0$-independent uniform bounds of Remark~\ref{rem:uniform}, and record the sharpness examples of Remark~\ref{rem:sharpness} (Figure~\ref{fig:sharpness}).

\begin{proof}[Proof of Theorem~\ref{thm:hadamard}]
We first prove Parts~(1) and~(3) in five steps, then deduce Part~(2).

\emph{Step 1: Place set $T$ and torsion-free residue-class grouping.}
Enlarge $S$ to the finite set $T\subset M_K^0$ consisting of $S$, $\{v_0\}\cap M_K^0$, and all finite places of $K$ at which any root $\alpha_i,\beta_j$ or any nonzero coefficient of any $P_i,Q_j$ is not a unit. By Proposition~\ref{prop:heights}(3), $Q_T$ is explicitly bounded in terms of $(Q_S,p,q,\Delta_F,\Delta_G,d_K,H_{F,G},v_0)$ (and independently of $v_0$ whenever $q\ge2$, as strict dominance puts $v_0\in T$ automatically). Set $L_T:=1+\log|D_K|+Q_T$.

Fix $r\in\{0,\dots,w_K-1\}$ and write $n=w_Km+r$. Grouping terms of $F(w_Km+r)$ with equal $w_K$-th powers $\alpha_i^{w_K}$ and terms of $G(w_Km+r)$ with equal $w_K$-th powers $\beta_j^{w_K}$ (discarding identically zero grouped polynomials) yields
\[
  F_r(m)=\sum_{i=1}^{p_r}\widetilde P_i(m)\tilde\alpha_i^m,\qquad G_r(m)=\sum_{j=1}^{q_r}\widetilde Q_j(m)\tilde\beta_j^m,
\]
where $\tilde\alpha_i,\tilde\beta_j\in\cO_{K,T}^\times$ are torsion-free within each sum by Lemma~\ref{lem:elem}(1), $\deg\widetilde P_i\le\Delta_F$, $\deg\widetilde Q_j\le\Delta_G$, and $\widetilde P_i,\widetilde Q_j\in\cO_{K,T}[m]\setminus\{0\}$. Putting $\Delta:=\max(\Delta_F,\Delta_G)$, substituting $n=w_Km+r$ multiplies archimedean coefficient norms by at most $(\Delta+1)(2w_K)^\Delta$ and does not increase non-archimedean norms; coalescing at most $\max(p,q)$ terms sharing a $w_K$-th power gives
\[
  h(1,\operatorname{coeff}\widetilde P_i),\;h(1,\operatorname{coeff}\widetilde Q_j)\le\log\bigl(\max(p,q)(\Delta+1)\bigr)+\Delta\log(2w_K)+\bigl(w_K-1+\max(p,q)\bigr)H_{F,G}=:\widetilde H.
\]
Because $|\beta_1|_{v_0}>|\beta_j|_{v_0}$ for all $j\ge2$, $\tilde\beta_1=\beta_1^{w_K}$ never merges with another root, so $\widetilde Q_1(m)=Q_1(w_Km+r)\beta_1^r\not\equiv0$ and $\tilde\theta:=\max_{2\le j\le q_r}|\tilde\beta_j/\tilde\beta_1|_{v_0}<1$ whenever $q_r\ge2$.

\emph{Degenerate cases ($p_r=0$ or $q_r=1$).} If $p_r=0$, then $F_r\equiv0$ and~\eqref{eq:had-prog} holds with $M_r=1$, $H_r\equiv0$. If $q_r=1$, then $G_r(m)=\widetilde Q_1(m)\tilde\beta_1^m$, so $\widetilde Q_1(m)F_r(m)=G_r(m)\sum_{i=1}^{p_r}\widetilde P_i(m)(\tilde\alpha_i/\tilde\beta_1)^m$ identically (giving $M_r=1$, and $P_r\equiv1$ when $\Delta_G=0$). Assume henceforth that $p_r\ge1$ and $q_r\ge2$.

\emph{Step 2: Exact $v_0$-adic geometric expansion with $v_0$-adic weight-cutoff truncation.}
Put $\tilde\rho_j:=\tilde\beta_j/\tilde\beta_1\in\cO_{K,T}^\times$ ($2\le j\le q_r$), so $\tilde\theta=\max_{2\le j\le q_r}|\tilde\rho_j|_{v_0}<1$, and $\rho_{\max}:=\max_{1\le i\le p_r}|\tilde\alpha_i/\tilde\beta_1|_{v_0}>0$. By Lemma~\ref{lem:elem}(3) (using both the second and fourth bullets and $\varepsilon_{v_0}\le d_K$), for every $m>1+e^{2d_K\widetilde H}$ we have $\widetilde Q_1(m)\ne0$ and
\[
  \max_{2\le j\le q_r}\left|\frac{\widetilde Q_j(m)}{\widetilde Q_1(m)}\right|_{v_0}\le(\Delta_G+1)^{2d_K}(m+1)^{2d_K\Delta_G}e^{2d_K\widetilde H}=:C_Q(m+1)^{2d_K\Delta_G}.
\]
Let $m_1\in\N$ be the explicit threshold (via Lemma~\ref{lem:elem}(4)) above which $m>1+e^{2d_K\widetilde H}$ and $q_r C_Q(m+1)^{2d_K\Delta_G}\tilde\theta^{m/4}\le\frac12$. Then for all $m\ge m_1$, the perturbation $v_m:=\sum_{j=2}^{q_r}\frac{\widetilde Q_j(m)}{\widetilde Q_1(m)}\tilde\rho_j^m$ satisfies $|v_m|_{v_0}\le\frac12\tilde\theta^{3m/4}\le\frac12$ (at both archimedean and non-archimedean $v_0$, since $(1+v_m)^{-1}=\sum_{\nu=0}^\infty(-1)^\nu v_m^\nu$ has integer coefficients $\pm1$). Thus $G_r(m)=\widetilde Q_1(m)\tilde\beta_1^m(1+v_m)\ne0$, and for any integer $M\ge2$ (chosen in Step~3),
\[
  \widetilde Q_1(m)^M\frac{F_r(m)}{G_r(m)}=\sum_{\nu=0}^{M-1}(-1)^\nu\widetilde Q_1(m)^{M-1-\nu}\sum_{i=1}^{p_r}\widetilde P_i(m)\left(\frac{\tilde\alpha_i}{\tilde\beta_1}\right)^m\left(\sum_{j=2}^{q_r}\widetilde Q_j(m)\tilde\rho_j^m\right)^\nu+\widetilde Q_1(m)^M R_M(m),
\]
with exact remainder bound
\begin{equation}\label{eq:had-rem1}
  \bigl|\widetilde Q_1(m)^M R_M(m)\bigr|_{v_0}\le 2\,|\widetilde Q_1(m)|_{v_0}^{M-1}\left(\sum_{i=1}^{p_r}|\widetilde P_i(m)|_{v_0}\right)\rho_{\max}^m\,\tilde\theta^{3Mm/4}.
\end{equation}
Define the $v_0$-adic cutoff $R_{\mathrm{cut}}:=\rho_{\max}\tilde\theta^M$ and kept index set
\[
  \cM_M^{(F,G)}:=\left\{(i,\be)\in\{1,\dots,p_r\}\times\N^{q_r-1} : \left|\frac{\tilde\alpha_i}{\tilde\beta_1}\right|_{v_0}\prod_{j=2}^{q_r}|\tilde\rho_j|_{v_0}^{e_j}>R_{\mathrm{cut}}\right\}.
\]
Every $(i,\be)\in\cM_M^{(F,G)}$ obeys $|\be|<M$, so $|\cM_M^{(F,G)}|\le p_r\binom{M+q_r-2}{q_r-1}$. Let $\tilde\gamma_1,\dots,\tilde\gamma_{\tilde s}\in\cO_{K,T}^\times$ be the distinct values of $(\tilde\alpha_i/\tilde\beta_1)\tilde\brho^{\be}$ over $\cM_M^{(F,G)}$. Since $M\ge2$, choosing $i_0$ with $|\tilde\alpha_{i_0}/\tilde\beta_1|_{v_0}=\rho_{\max}$ and $j_*$ with $|\tilde\rho_{j_*}|_{v_0}=\tilde\theta$ gives both $\tilde\gamma_1=\tilde\alpha_{i_0}/\tilde\beta_1$ and $\tilde\gamma_2=\tilde\gamma_1\tilde\rho_{j_*}$ in $\{\tilde\gamma_1,\dots,\tilde\gamma_{\tilde s}\}$, so $\tilde s\ge2$, and by Lemma~\ref{lem:elem}(1) the $\tilde\gamma_\ell$ are pairwise distinct and torsion-free. Every kept $\tilde\gamma_\ell$ satisfies $|\tilde\gamma_\ell|_{v_0}>R_{\mathrm{cut}}$, whereas every discarded $(i,\be)$ with $|\be|<M$ has modulus at most $R_{\mathrm{cut}}\le\rho_{\max}\tilde\theta^{3M/4}$.

Collecting polynomial coefficients of each $\tilde\gamma_\ell$ over $\cM_M^{(F,G)}$, define
\[
  \Lambda_\ell(m):=\sum_{\substack{(i,\be)\in\cM_M^{(F,G)} \\ (\tilde\alpha_i/\tilde\beta_1)\tilde\brho^{\be}=\tilde\gamma_\ell}}(-1)^{|\be|}\binom{|\be|}{\be}\widetilde Q_1(m)^{M-1-|\be|}\widetilde P_i(m)\prod_{j=2}^{q_r}\widetilde Q_j(m)^{e_j}=\sum_{e=0}^{E_M}\lambda_{\ell,e}m^e\in\cO_{K,T}[m],
\]
where $E_M:=\Delta_F+(M-1)\Delta_G$. Writing $y_m:=F_r(m)/G_r(m)$ and combining~\eqref{eq:had-rem1} with the finitely many discarded terms of $|\be|<M$ gives, for all $m\ge m_1$,
\begin{equation}\label{eq:had-approx}
  \left|\widetilde Q_1(m)^M y_m-\sum_{\ell=1}^{\tilde s}\sum_{e=0}^{E_M}\lambda_{\ell,e}(m^e\tilde\gamma_\ell^m)\right|_{v_0}\le C_{\mathrm{rem}}(M)(m+1)^{E_M}\rho_{\max}^m\tilde\theta^{3Mm/4}.
\end{equation}

\emph{Step 3: Bounding $|y_m|_u$ at $u\ne v_0$ via Theorem~\ref{thm:lvdp}(1), explicit $(M,t)$, and Theorem~\ref{thm:subspace}.}
Since $q_r\ge2$ and $\tilde\beta_2/\tilde\beta_1\in\cO_{K,T}^\times$ obeys $|\tilde\beta_2/\tilde\beta_1|_{v_0}<1$, the product formula ensures $(M_K^\infty\cup T)\setminus\{v_0\}\ne\emptyset$. For every $u\in(M_K^\infty\cup T)\setminus\{v_0\}$, apply Theorem~\ref{thm:lvdp}(1) to $G_r(m)$ with $\delta=1$, setting $M_{\mathrm{lb}}:=\max_{u\ne v_0}\Nlb(G_r,T,u,1)$. For every $m>M_{\mathrm{lb}}$, putting $M_{F,u}:=\max_i|\tilde\alpha_i|_u$ and $M_{G,u}:=\max_j|\tilde\beta_j|_u$, we have $|G_r(m)|_u\ge M_{G,u}^m e^{-m}$, while Lemma~\ref{lem:elem}(3) (noting $|m|_u\le1$ at $u\in T$) gives $|F_r(m)|_u\le C_{F,u}(m+1)^{\Delta_F\cdot\mathbf{1}_{u\in M_K^\infty}}M_{F,u}^m$ and $|\widetilde Q_1(m)|_u\le C_{Q,u}(m+1)^{\Delta_G\cdot\mathbf{1}_{u\in M_K^\infty}}$ with $C_{F,u}:=p_r^{\mathbf{1}_{u\in M_K^\infty}}(\Delta_F+1)^{\mathbf{1}_{u\in M_K^\infty}}e^{d_K\widetilde H/\varepsilon_u}$ and $C_{Q,u}:=(\Delta_G+1)^{\mathbf{1}_{u\in M_K^\infty}}e^{d_K\widetilde H/\varepsilon_u}$, whence
\begin{equation}\label{eq:had-other}
  \bigl|\widetilde Q_1(m)^M y_m\bigr|_u\le C_{Q,u}^M C_{F,u}(m+1)^{(M\Delta_G+\Delta_F)\cdot\mathbf{1}_{u\in M_K^\infty}}\left(\frac{M_{F,u}}{M_{G,u}}e\right)^m \qquad\bigl(u\in(M_K^\infty\cup T)\setminus\{v_0\}\bigr).
\end{equation}
Define the explicit $M$-independent constants
\begin{align*}
  B_{\mathrm{gr}}&:=\varepsilon_{v_0}\log\rho_{\max}+\sum_{u\in(M_K^\infty\cup T)\setminus\{v_0\}}\varepsilon_u\left(\log\frac{M_{F,u}}{M_{G,u}}+1\right),\qquad \eta_{v_0}:=\varepsilon_{v_0}\log(1/\tilde\theta)>0,\\
  \Lambda_{\mathrm{ht}}&:=\sum_{j=2}^{q_r}h(\tilde\rho_j),\qquad B'_{\mathrm{ht}}:=\frac1{d_K}\sum_{u\in M_K^\infty\cup T}\varepsilon_u\log\max\!\left(1,\frac{M_{F,u}}{M_{G,u}}e,\max_i\left|\frac{\tilde\alpha_i}{\tilde\beta_1}\right|_u\right),
\end{align*}
and choose
\[
  M:=\max\!\left(2,\;\left\lceil\frac{8\max(B_{\mathrm{gr}},0)+8}{3\eta_{v_0}}\right\rceil+2\right),\qquad t:=\left\lceil\frac{16 d_K(B'_{\mathrm{ht}}+M\Lambda_{\mathrm{ht}})}{3M\eta_{v_0}}\right\rceil,
\]
so that
\begin{equation}\label{eq:had-Mt}
  B_{\mathrm{gr}}-\frac34 M\eta_{v_0}\le-\frac38 M\eta_{v_0},\qquad \frac{d_K}{t+1}\bigl(B'_{\mathrm{ht}}+(M-1)\Lambda_{\mathrm{ht}}\bigr)\le\frac3{16}M\eta_{v_0}.
\end{equation}
Suppose $m>\max(m_1,M_{\mathrm{lb}})$ satisfies $y_m=F_r(m)/G_r(m)\in\cO_{K,S}\subseteq\cO_{K,T}$. Form the vector of dimension $r_0:=1+\tilde s(E_M+1)\ge3$ over $K$:
\[
  \bx_m:=\Bigl(\widetilde Q_1(m)^M y_m,\;\bigl(m^e\tilde\gamma_\ell^m\bigr)_{1\le\ell\le\tilde s,\,0\le e\le E_M}\Bigr)\in\cO_{K,T}^{r_0}\setminus\{0\},
\]
and the $R_0=r_0+1$ linear forms consisting of the $r_0$ coordinate forms $X_0,(X_{\ell,e})$ together with $L_{r_0}(X):=X_0-\sum_{\ell=1}^{\tilde s}\sum_{e=0}^{E_M}\lambda_{\ell,e}X_{\ell,e}$ (height $H_{\mathrm{form}}:=H(L)$ explicit). At $v_0$ replace $X_0$ by $L_{r_0}$; at all $u\ne v_0$ take the coordinate frame.

Since $\bx_m\in\cO_{K,T}^{r_0}$, the denominator of $\Lambda(L,T,f;\bx_m)$ is at least $\exp(r_0 d_K h(\bx_m))$, while the $\tilde s(E_M+1)$ coordinate forms multiply to at most $(m+1)^{d_K\tilde s E_M(E_M+1)/2}$. Combining with~\eqref{eq:had-approx} at $v_0$ and~\eqref{eq:had-other} at $u\ne v_0$ gives
\[
  \Lambda(L,T,f;\bx_m)\le C_1(M)(m+1)^{E_{\mathrm{tot}}}\exp\!\left(m\left(B_{\mathrm{gr}}-\frac34 M\eta_{v_0}\right)-r_0 d_K h(\bx_m)\right)
\]
where $C_1(M):=C_{\mathrm{rem}}(M)^{\varepsilon_{v_0}}\prod_{u\ne v_0}(C_{Q,u}^M C_{F,u})^{\varepsilon_u}$ and $E_{\mathrm{tot}}:=\varepsilon_{v_0}E_M+d_K\bigl(M\Delta_G+\Delta_F+\frac12\tilde s E_M(E_M+1)\bigr)$. At $v_0$, the bound $|G_r(m)|_{v_0}\ge\frac12|\widetilde Q_1(m)|_{v_0}|\tilde\beta_1|_{v_0}^m$ yields
\[
  \bigl|\widetilde Q_1(m)^M y_m\bigr|_{v_0}\le 2C_{Q,v_0}^{M-1}C_{F,v_0}(m+1)^{((M-1)\Delta_G+\Delta_F)\cdot\mathbf{1}_{v_0\in M_K^\infty}}\rho_{\max}^m.
\]
Because $(m+1)$ factors occur only at archimedean places (multiplicities summing to $d_K$), we obtain $h(\bx_m)\le C_{\mathrm{ht}}(M)+E'_M\log(m+1)+m(B'_{\mathrm{ht}}+(M-1)\Lambda_{\mathrm{ht}})$ with $E'_M=M\Delta_G+\Delta_F+E_M$ and $C_{\mathrm{ht}}(M):=\frac1{d_K}\bigl(\varepsilon_{v_0}\log\max(1,\allowbreak 2C_{Q,v_0}^{M-1}C_{F,v_0})+\sum_{u\ne v_0}\varepsilon_u\log\max(1,\allowbreak C_{Q,u}^M C_{F,u})\bigr)$, while comparing coordinates $(\ell=1,e=0)$ and $(\ell=2,e=0)$ gives $h(\bx_m)\ge m\,h(\tilde\rho_{j_*})\ge\frac{\eta_{v_0}}{d_K}m$.

Setting $A_{\mathrm{sub}}:=\log\max(1,C_1(M))+\frac{d_K}{t+1}C_{\mathrm{ht}}(M)$ and $B_{\mathrm{sub}}:=E_{\mathrm{tot}}+\frac{d_K}{t+1}E'_M$, by~\eqref{eq:had-Mt} and Lemma~\ref{lem:elem}(4), for every $m$ exceeding
\begin{multline*}
  M_{\mathrm{sub}}^{(r)}:=\max\!\Biggl(m_1,\;\lceil M_{\mathrm{lb}}\rceil,\;\left\lceil\frac{32A_{\mathrm{sub}}}{3M\eta_{v_0}}+\frac{32B_{\mathrm{sub}}}{3M\eta_{v_0}}\log\!\left(1+\frac{32B_{\mathrm{sub}}}{3M\eta_{v_0}}\right)+1\right\rceil,\\
  \left\lceil\frac{d_K}{\eta_{v_0}}\Csub(r_0,r_0+1,d_K,t)\bigl(1+H_{\mathrm{form}}+L_T\bigr)\right\rceil\Biggr),
\end{multline*}
Theorem~\ref{thm:subspace} yields $\bz=(z_0,(z_{\ell,e}))\in K^{r_0}\setminus\{0\}$ with $h(\bz)\le H_{\max}:=4^{r_0}(r_0+1)^2(1+H_{\mathrm{form}})$ such that
\begin{equation}\label{eq:had-hyp}
  z_0\widetilde Q_1(m)^M y_m+\sum_{\ell=1}^{\tilde s}Z_\ell(m)\tilde\gamma_\ell^m=0,\qquad Z_\ell(X):=\sum_{e=0}^{E_M}z_{\ell,e}X^e\in K[X].
\end{equation}

\emph{Step 4: Algebraic descent and exact polynomial-coefficient matching.}
\emph{Case A ($z_0=0$).} Clearing denominators of $\bz$ via Lemma~\ref{lem:elem}(2) yields polynomials $Z'_\ell\in\cO_K[X]$ (not all zero) of degree at most $E_M$ and coefficient height at most $((r_0-1)d_K+1)H_{\max}=:H'_A$ with $\sum_\ell Z'_\ell(m)\tilde\gamma_\ell^m=0$. Put $M_A^{(r)}:=\NPE(\tilde s,E_M,H'_A;d_K,L_T,\kappa_A)$ where $\kappa_A:=\min_{\ell\ne\ell'}h(\tilde\gamma_\ell/\tilde\gamma_{\ell'})>0$. If only one $Z'_{\ell_0}\not\equiv0$, Lemma~\ref{lem:elem}(3) gives $m\le 1+e^{2d_K H'_A}$; if at least two are nonzero, Lemma~\ref{lem:pe} gives $m\le M_A^{(r)}$.

\emph{Case B ($z_0\ne0$).} Set $U_\ell(X):=-z_0^{-1}Z_\ell(X)\in K[X]$ (degree at most $E_M$, coefficient height at most $H_{\max}$). Multiplying~\eqref{eq:had-hyp} by $-z_0^{-1}G_r(m)$ yields
\begin{equation}\label{eq:had-alg}
  \widetilde Q_1(m)^M F_r(m)-G_r(m)\sum_{\ell=1}^{\tilde s}U_\ell(m)\tilde\gamma_\ell^m=0.
\end{equation}
Every exponential in~\eqref{eq:had-alg} lies in $\cE'_r:=\{\tilde\alpha_1,\dots,\tilde\alpha_{p_r}\}\cup\{\tilde\beta_j\tilde\gamma_\ell:1\le j\le q_r,\,1\le\ell\le\tilde s\}\subset\cO_{K,T}^\times$, whose distinct elements $\eta_1,\dots,\eta_{U'}$ ($U'\le p_r+q_r\tilde s$) are torsion-free by Lemma~\ref{lem:elem}(1). Grouping like exponentials turns~\eqref{eq:had-alg} into $\sum_{\nu=1}^{U'}C_\nu(m)\eta_\nu^m=0$, where $\deg C_\nu\le E_{\mathrm{eq}}:=M\Delta_G+\Delta_F=E_M+\Delta_G$. Bounding $\|(1,\operatorname{coeff}C_1,\dots,\operatorname{coeff}C_{U'})\|_u$ simultaneously at every $u\in M_K$ (using $\|(1,\operatorname{coeff}U_\ell)\|_u\le\|(1,z_0^{-1}\bz)\|_u$) gives the explicit joint affine coefficient height bound
\[
  H_B:=\log(p_r+q_r\tilde s)+M\log(\Delta_G+1)+\log(\Delta_F+1)+\log(E_M+1)+(M+p_r+q_r)\widetilde H+H_{\max}.
\]
\begin{itemize}
  \item \emph{Subcase B2 (some $C_{\nu_0}(X)\not\equiv0$).} Clearing denominators simultaneously on the concatenated coefficient vector of all $U'$ polynomials $C_1,\dots,C_{U'}$ (of length $U'(E_{\mathrm{eq}}+1)$) via Lemma~\ref{lem:elem}(2) produces polynomials in $\cO_{K,T}[X]$ of degree at most $E_{\mathrm{eq}}$ and coefficient height at most $H'_B:=\bigl((U'(E_{\mathrm{eq}}+1)-1)d_K+1\bigr)H_B$.
  Put $M_B^{(r)}:=\NPE(U',E_{\mathrm{eq}},H'_B;d_K,L_T,\kappa_B)$ where $\kappa_B:=\min_{\nu\ne\nu'}h(\eta_\nu/\eta_{\nu'})>0$. If only one $C_{\nu_0}\not\equiv0$, Lemma~\ref{lem:elem}(3) gives $m\le 1+e^{2d_K H'_B}$; otherwise at least two are nonzero, and Lemma~\ref{lem:pe} gives $m\le M_B^{(r)}$.
  \item \emph{Subcase B1 ($C_\nu(X)\equiv0$ identically for all $\nu=1,\dots,U'$).} Then for every $m'\in\N$,
  \begin{equation}\label{eq:had-id}
    \widetilde Q_1(m')^M F_r(m')=G_r(m')\sum_{\ell=1}^{\tilde s}U_\ell(m')\tilde\gamma_\ell^{m'}.
  \end{equation}
  Put $\tau_{\min}:=\min_{1\le\ell\le\tilde s}|\tilde\gamma_\ell|_{v_0}>R_{\mathrm{cut}}$ and $\delta:=\frac12\log(\tau_{\min}/R_{\mathrm{cut}})>0$. By Lemma~\ref{lem:elem}(3), $|v_{m'}|_{v_0}\le e^{o(m')}\tilde\theta^{m'}$ as $m'\to\infty$, so the degree-$\ge M$ remainder and all discarded terms with $|\be|<M$ satisfy $|\widetilde Q_1(m')^M y_{m'}-\sum_{\ell=1}^{\tilde s}\Lambda_\ell(m')\tilde\gamma_\ell^{m'}|_{v_0}\le e^{o(m')}R_{\mathrm{cut}}^{m'}$ as $m'\to\infty$. Comparing with~\eqref{eq:had-id} gives
  \[
    \left|\sum_{\ell=1}^{\tilde s}\bigl(U_\ell(m')-\Lambda_\ell(m')\bigr)\tilde\gamma_\ell^{m'}\right|_{v_0}\le e^{o(m')}R_{\mathrm{cut}}^{m'} \qquad (m'\to\infty).
  \]
  If $U_\ell-\Lambda_\ell\not\equiv0$ for some $\ell$, clear all coefficient denominators into $\cO_K$ by a fixed $M_0\in\Z_{>0}$ and apply Theorem~\ref{thm:lvdp}(1) with $\delta=\frac12\log(\tau_{\min}/R_{\mathrm{cut}})$: the resulting lower bound $(\sqrt{\tau_{\min}R_{\mathrm{cut}}})^{m'}$ contradicts $|M_0|_{v_0}e^{o(m')}R_{\mathrm{cut}}^{m'}$ for large $m'$. Hence $U_\ell(X)\equiv\Lambda_\ell(X)$ identically for every $\ell=1,\dots,\tilde s$.
\end{itemize}

\emph{Step 5: Assembly of $\NHad$ and general decision algorithm.}
Set
\[
  \NHad:=\max_{0\le r<w_K}\Bigl(w_K\cdot\max\bigl(M_{\mathrm{sub}}^{(r)},\;\lceil M_A^{(r)}\rceil,\;\lceil M_B^{(r)}\rceil,\;\lceil 1+e^{2d_K H'_A}\rceil,\;\lceil 1+e^{2d_K H'_B}\rceil\bigr)+r\Bigr)\in\N,
\]
taking the $r$-th term to be $0$ on degenerate classes $p_r=0$ or $q_r=1$ (using certified integer overestimates from rational enclosures in Part~(3)). This proves Part~(1) with $M_r=M$ and $H_r(m)=\sum_{\ell=1}^{\tilde s}\Lambda_\ell(m)\tilde\gamma_\ell^m$.

For Part~(3), on each residue class $r\in\{0,\dots,w_K-1\}$:
\begin{enumerate}
  \item If $p_r=0$, output $M_r=1$ and $H_r\equiv0$. If $q_r=1$, output $M_r=1$ and $H_r(m)=\sum_{i=1}^{p_r}\widetilde P_i(m)(\tilde\alpha_i/\tilde\beta_1)^m$.
  \item Otherwise ($p_r\ge1$ and $q_r\ge2$), compute $M_r$ and $(\Lambda_\ell(X))_{\ell=1}^{\tilde s}$ from $\cM_{M_r}^{(F,G)}$, and test $\widetilde Q_1(X)^{M_r}F_r(X)\stackrel{?}{=}G_r(X)\sum_{\ell=1}^{\tilde s}\Lambda_\ell(X)\tilde\gamma_\ell^X$ coefficient-by-coefficient on $\cE'_r$. If YES, output $(\widetilde Q_1^{M_r},H_r)$; if NO, directly test $G(n)\ne0$ and $F(n)/G(n)\in\cO_{K,S}$ for all $n=w_Km+r\le\NHad$.
\end{enumerate}

\emph{Proof of Part~(2) (Simple denominator: trivial multiplier and exact $S$-integrality decision).}
Suppose $G$ is simple ($\Delta_G=0$, so $Q_j(X)=b_j\in K^\times$). Then $\widetilde Q_1(m)=b_1\beta_1^r\in\cO_{K,T}^\times$ is a nonzero constant, so dividing~\eqref{eq:had-id} by $(b_1\beta_1^r)^{M_r}$ yields $F_r(m)=G_r(m)\widetilde H_r(m)$ for all $m\in\N$, with $\widetilde H_r(m)=\sum_{\ell=1}^{\tilde s}\widetilde\Lambda_\ell(m)\tilde\gamma_\ell^m$, where $\widetilde\Lambda_\ell=(b_1\beta_1^r)^{-M_r}\Lambda_\ell\in\cO_{K,T}[X]$ (and on degenerate classes $q_r=1$, $\widetilde H_r(m)=\sum_{i=1}^{p_r}(b_1\beta_1^r)^{-1}\widetilde P_i(m)(\tilde\alpha_i/\tilde\beta_1)^m$ has the exact same form with pairwise distinct torsion-free $\tilde\gamma_\ell\in\cO_{K,T}^\times$; if $\Delta_F=0$ as well, then $E_M=0$ and $\widetilde H_r$ is simple).

To decide the exact set $\{n\in\N : G(n)\ne0 \text{ and } F(n)/G(n)\in\cO_{K,S}\}$, run Part~(3) on each residue class $r\in\{0,\dots,w_K-1\}$. On every non-progression class, Part~(3) already outputs the exact finite set of solutions $n\le\NHad$. On a progression class $r$, first compute the finite set $Z_r:=\{m\in\N : G_r(m)=0\}$ explicitly (empty if $q_r=1$, and bounded by $m<m_1$ from Step~2 or by Lemma~\ref{lem:pe} with $E=0$ if $q_r\ge2$). For every $m\notin Z_r$, $F_r(m)/G_r(m)=\widetilde H_r(m)\in\cO_{K,T}$, so $F_r(m)/G_r(m)\in\cO_{K,S}$ if and only if $|\widetilde H_r(m)|_v\le1$ for all $v\in T\setminus S$. If $\widetilde H_r\equiv0$, then every $m\in\N\setminus Z_r$ is $S$-integral. Otherwise discard all identically zero $\widetilde\Lambda_\ell$ and test each finite place $v\in T\setminus S$:
\begin{itemize}
  \item \emph{Case 1:} If $M_v:=\max_{\widetilde\Lambda_\ell\not\equiv0}|\tilde\gamma_\ell|_v>1$ for some $v\in T\setminus S$, then Theorem~\ref{thm:lvdp}(1) (which covers both one surviving term and multiple terms) with $\delta=\frac12\log M_v>0$ yields $|\widetilde H_r(m)|_v\ge M_v^{m/2}>1$ for all $m>\Nlb(\widetilde H_r,T,v,\frac12\log M_v)$. Testing the finitely many $m\le\Nlb(\widetilde H_r,\allowbreak T,v,\frac12\log M_v)$ outside $Z_r$ yields the exact finite set of $S$-integral indices on class~$r$.
  \item \emph{Case 2:} If $M_v\le1$ for every $v\in T\setminus S$, then every surviving $\tilde\gamma_\ell$ lies in $\cO_{K,S}$. Choose an explicit positive integer $D\in\Z_{>0}$ (via Lemma~\ref{lem:elem}(2)) clearing all denominators of the coefficients of every $\widetilde\Lambda_\ell$ into $\cO_{K,S}[X]$. If $D\cO_{K,S}=\cO_{K,S}$ (i.e., every prime ideal dividing $D\cO_K$ lies in $S$), then $\widetilde H_r(m)\in\cO_{K,S}$ for all $m\in\N\setminus Z_r$. Otherwise, $\widetilde H_r(m)\in\cO_{K,S}$ if and only if $D\widetilde H_r(m)\equiv0\pmod{D\cO_{K,S}}$. By the Chinese Remainder Theorem in the Dedekind domain $\cO_{K,S}$,
  \[
    \cO_{K,S}/D\cO_{K,S}\cong\prod_{\substack{\mathfrak p\mid D\cO_K \\ \mathfrak p\notin S}}\cO_K/\mathfrak p^{e_{\mathfrak p}},\qquad e_{\mathfrak p}:=\ord_{\mathfrak p}(D).
  \]
  Identifying $\cO_{K,S}/\mathfrak p^{e_{\mathfrak p}}\cO_{K,S}\cong\cO_K/\mathfrak p^{e_{\mathfrak p}}$, if $\ord_{\mathfrak p}(\tilde\gamma_\ell)>0$ then $\tilde\gamma_\ell^m\equiv0\pmod{\mathfrak p^{e_{\mathfrak p}}\cO_{K,S}}$ for all $m\ge e_{\mathfrak p}$, whereas if $\ord_{\mathfrak p}(\tilde\gamma_\ell)=0$ then $m\mapsto\tilde\gamma_\ell^m\bmod\mathfrak p^{e_{\mathfrak p}}\cO_{K,S}$ is purely periodic with period dividing $|(\cO_K/\mathfrak p^{e_{\mathfrak p}})^\times|=\Nm\mathfrak p^{e_{\mathfrak p}-1}(\Nm\mathfrak p-1)$; meanwhile $m\mapsto D\widetilde\Lambda_\ell(m)\bmod\mathfrak p^{e_{\mathfrak p}}\cO_{K,S}$ has period dividing $D$. Setting
  \[
    m_0:=\max_{\substack{\mathfrak p\mid D\cO_K \\ \mathfrak p\notin S}}e_{\mathfrak p},\qquad \Pi:=\lcm\!\left(D,\;\lcm_{\substack{\mathfrak p\mid D\cO_K \\ \mathfrak p\notin S}}\Nm\mathfrak p^{e_{\mathfrak p}-1}(\Nm\mathfrak p-1)\right),
  \]
  the condition $D\widetilde H_r(m)\equiv0\pmod{D\cO_{K,S}}$ is strictly periodic of period dividing $\Pi$ for all $m\ge m_0$. Putting $m_*:=\max(\{m_0\}\cup\{z+1:z\in Z_r\})$, checking $0\le m<m_*$ gives the exact finite part and checking $m_*\le m<m_*+\Pi$ yields the exact disjoint, unpunctured arithmetic progressions on class~$r$. \qedhere
\end{itemize}
\end{proof}

\begin{remark}[True $v_0$-independent uniform bounds for $\NPisot$ and $\NHad$]\label{rem:uniform}
In Theorems~\ref{thm:pisot} and~\ref{thm:hadamard}, evaluating the explicit formulas of Steps~1--5 using the exact instance values $(\tilde\theta,\kappa)$ keeps the algorithmic thresholds as sharp as possible. Nevertheless, $\NPisot$ (resp.\ $\NHad$) also admits an explicit \emph{uniform} elementary upper bound depending solely on $(k,d,d_K,|D_K|,H_a)$ (resp.\ $(p,q,\Delta_F,\Delta_G,\allowbreak d_K,|D_K|,Q_S,H_{F,G})$), completely independent of the place $v_0\in M_K$:
\begin{enumerate}
  \item \emph{Eliminating $v_0$ from $Q_{T_L}$ and $Q_T$:} If $k=1$ then $\NPisot=0$, and if $q=1$ then $\NHad=0$. Otherwise ($k\ge2$ or $q\ge2$), if $v_0\in M_K^0$ then strict dominance $|\alpha_1|_{v_0}>|\alpha_2|_{v_0}$ (resp.\ $|\beta_1|_{v_0}>|\beta_2|_{v_0}$) forbids both roots from being $v_0$-adic units, so $v_0$ lies automatically inside the root support; hence $Q_{T_L}\le 4k d_L H_a$ (resp.\ $Q_T\le Q_S+2d_K(p(\Delta_F+2)+q(\Delta_G+2))H_{F,G}$), $|T|\le Q_T/\log 2$, and in Theorem~\ref{thm:pisot} Step~2 one has $p_{w_0}^{e_{w_0}f_{w_0}/(p_{w_0}-1)}\le\Nm\mathfrak p_{w_0}^{d_L}\le e^{2d_L^2 H_a}$ and $|d|_{w_0}^{-1}\le d^{d_L}$.
  \item \emph{Uniform lower bound on $\kappa$:} Every $\tilde\gamma_j$ and $\eta_\nu$ in Theorems~\ref{thm:pisot} and~\ref{thm:hadamard} lies in $K^\times$. By Blanksby and Montgomery~\cite[Theorem~1]{BlanksbyMontgomery1971}, every algebraic integer $\xi$ of degree $e\ge2$ that is not a root of unity has Mahler measure $M(\xi)>1+(52 e\log(6e))^{-1}$, hence $h(\xi)=\frac1e\log M(\xi)>(53 e^2\log(6e))^{-1}$; if $\xi\in K^\times$ is non-integral or rational (and not a root of unity), then $h(\xi)\ge(\log 2)/d_K>(53 d_K^2\log(6 d_K))^{-1}$. Thus every gap $\kappa_\beta,\kappa_A,\kappa_B$ obeys $\kappa>(53 d_K^2\log(6 d_K))^{-1}$.
  \item \emph{Uniform lower bound on $\log(1/\tilde\theta)$:} For any ratio $\xi=\alpha_i/\alpha_1$ with $|\xi|_{v_0}<1$, if $v_0\in M_K^0$ then $|\xi|_{v_0}\le(\Nm\mathfrak p_{v_0})^{-1}\le\frac12$, so $\log(1/|\xi|_{v_0})\ge\log 2$. If $v_0\in M_K^\infty$ (real or complex), the real algebraic number $\eta:=|\sigma_{v_0}(\xi)|^2=\sigma_{v_0}(\xi)\overline{\sigma_{v_0}(\xi)}<1$ lies in $K\cdot\overline K$ of degree at most $d_K^2$ and height at most $4H_a$; Liouville's inequality gives $1-\eta\ge 2^{-d_K^2}e^{-4d_K^2 H_a}$, whence $\log(1/|\xi|_{v_0})=-\frac12\log\eta\ge\frac12(1-\eta)\ge\frac12\exp(-d_K^2(\log 2+4H_a))$ (identically with $H_{F,G}$ for $\beta_j/\beta_1$).
\end{enumerate}
\end{remark}

\begin{figure}[t]
\centering
\begin{tikzpicture}[font=\footnotesize, >=Stealth]
\begin{scope}[xshift=0cm]
  \draw[rounded corners=3pt, draw=slate!60, line width=0.6pt, fill=white]
    (-0.45,-0.75) rectangle (7.45,5.30);
  \node[font=\footnotesize\bfseries, text=slate!95!black, anchor=west] at (-0.22,4.92)
    {(a) Pisot $d$-th root: simplicity is sharp};
  \node[font=\scriptsize, text=slate!85, anchor=west] at (-0.22,4.58)
    {$a(n) = n\cdot 4^n$ ($d=2$): square if and only if $n = m^2$};
  \def\sx{0.185}
  \def\by{1.15}
  \draw[rounded corners=2pt, draw=slate!60, fill=slate!7, line width=0.55pt]
    (-0.18,3.70) rectangle (7.22,4.24);
  \node[font=\scriptsize, text=slate!95!black, anchor=center] at (3.52,3.97)
    {Non-simple $a(n)$: hits at $n=m^2$, no progression};
  \draw[slate!85, line width=0.7pt, ->] (-0.02,\by) -- (7.08,\by);
  \foreach \nv in {1, 5, 10, 15, 20, 25, 30, 35}{
    \draw[slate!55, line width=0.45pt] ({\nv*\sx},\by) -- ({\nv*\sx},{\by-0.10});
    \node[font=\scriptsize, text=slate!85, anchor=north] at ({\nv*\sx},{\by-0.12}) {\nv};
  }
  \node[font=\scriptsize, text=slate!90, anchor=north] at (3.50,0.54) {index $n$};
  \foreach \nv in {2,3,5,6,7,8,10,11,12,13,14,15,17,18,19,20,21,22,23,24,26,27,28,29,30,31,32,33,34,35}{
    \draw[slate!35, line width=0.55pt] ({\nv*\sx},\by) -- ({\nv*\sx},{\by+0.22});
  }
  \foreach \nv/\ml in {1/1^2, 4/2^2, 9/3^2, 16/4^2, 25/5^2, 36/6^2}{
    \draw[newgreen!90!black, line width=1.30pt] ({\nv*\sx},\by) -- ({\nv*\sx},{\by+1.62});
    \fill[newgreen!90!black] ({\nv*\sx},{\by+1.62}) circle (2.3pt);
    \node[font=\scriptsize\bfseries, text=newgreen!85!black, anchor=south]
      at ({\nv*\sx},{\by+1.74}) {$\ml$};
  }
  \draw[decorate, decoration={brace, mirror, amplitude=3pt}, slate!75, line width=0.55pt]
    ({9.55*\sx},{\by+0.88}) -- ({15.45*\sx},{\by+0.88});
  \node[font=\scriptsize, text=failred!90!black, anchor=north]
    at ({12.5*\sx},{\by+0.78}) {gap $7$};
  \draw[decorate, decoration={brace, mirror, amplitude=3pt}, slate!75, line width=0.55pt]
    ({16.55*\sx},{\by+0.88}) -- ({24.45*\sx},{\by+0.88});
  \node[font=\scriptsize, text=failred!90!black, anchor=north]
    at ({20.5*\sx},{\by+0.78}) {gap $9$};
  \draw[decorate, decoration={brace, mirror, amplitude=3pt}, slate!75, line width=0.55pt]
    ({25.55*\sx},{\by+0.88}) -- ({35.45*\sx},{\by+0.88});
  \node[font=\scriptsize, text=failred!90!black, anchor=north]
    at ({30.5*\sx},{\by+0.78}) {gap $11$};
  \node[font=\scriptsize, text=slate!85, anchor=center] at (3.50,-0.32)
    {Gaps $2m+1 \to \infty$ escape every arithmetic progression};
\end{scope}
\begin{scope}[xshift=8.40cm]
  \draw[rounded corners=3pt, draw=slate!60, line width=0.6pt, fill=white]
    (-0.45,-0.75) rectangle (7.45,5.30);
  \node[font=\footnotesize\bfseries, text=slate!95!black, anchor=west] at (-0.22,4.92)
    {(b) Hadamard quotient: multiplier is sharp};
  \node[font=\scriptsize, text=slate!85, anchor=west] at (-0.22,4.58)
    {$F(n)=2^n-2,\; G(n)=n$: integral at $n=1$, primes $p$};
  \def\sx{0.185}
  \def\by{1.15}
  \draw[rounded corners=2pt, draw=slate!60, fill=slate!7, line width=0.55pt]
    (-0.18,3.70) rectangle (7.22,4.24);
  \node[font=\scriptsize, text=slate!95!black, anchor=center] at (3.52,3.97)
    {Needs factor $n$ \;\;$\big|$\;\; Simple $G$: factor $1$, decidable};
  \draw[slate!85, line width=0.7pt, ->] (-0.02,\by) -- (7.08,\by);
  \foreach \nv in {1, 5, 10, 15, 20, 25, 30, 35}{
    \draw[slate!55, line width=0.45pt] ({\nv*\sx},\by) -- ({\nv*\sx},{\by-0.10});
    \node[font=\scriptsize, text=slate!85, anchor=north] at ({\nv*\sx},{\by-0.12}) {\nv};
  }
  \node[font=\scriptsize, text=slate!90, anchor=north] at (3.50,0.54) {index $n$};
  \foreach \nv in {4,6,8,9,10,12,14,15,16,18,20,21,22,24,25,26,27,28,30,32,33,34,35,36}{
    \draw[slate!35, line width=0.55pt] ({\nv*\sx},\by) -- ({\nv*\sx},{\by+0.22});
  }
  \foreach \nv in {1,2,3,5,7,11,13,17,19,23,29,31}{
    \draw[navy!90!black, line width=1.10pt] ({\nv*\sx},\by) -- ({\nv*\sx},{\by+1.62});
    \fill[navy!90!black] ({\nv*\sx},{\by+1.62}) circle (1.75pt);
  }
  \node[font=\scriptsize\bfseries, text=navy, anchor=base] at ({1.96*\sx},{\by+1.84}) {$1,\!2,\!3$};
  \node[font=\scriptsize\bfseries, text=navy, anchor=base] at ({5*\sx},{\by+1.84}) {$5$};
  \node[font=\scriptsize\bfseries, text=navy, anchor=base] at ({7*\sx},{\by+1.84}) {$7$};
  \node[font=\scriptsize\bfseries, text=navy, anchor=base] at ({12*\sx},{\by+1.84}) {$11,\!13$};
  \node[font=\scriptsize\bfseries, text=navy, anchor=base] at ({18*\sx},{\by+1.84}) {$17,\!19$};
  \node[font=\scriptsize\bfseries, text=navy, anchor=base] at ({23*\sx},{\by+1.84}) {$23$};
  \node[font=\scriptsize\bfseries, text=navy, anchor=base] at ({30*\sx},{\by+1.84}) {$29,\!31$};
  \node[font=\scriptsize, text=slate!85, anchor=center] at (3.50,-0.32)
    {Primes (+ pseudoprimes $\ge 341$); $n\cdot\frac{2^n-2}{n}=2^n-2$};
\end{scope}
\end{tikzpicture}
\caption{Sharpness of hypotheses in Theorems~\ref{thm:pisot} and~\ref{thm:hadamard} (Remark~\ref{rem:sharpness}). Left: the non-simple recurrence $a(n)=n\cdot 4^n$ is a rational square if and only if $n=m^2$, yielding infinitely many square hits with gaps $2m+1\to\infty$ that escape every arithmetic progression. Right: for $F(n)=2^n-2$ and non-simple $G(n)=n$, the quotient $F(n)/G(n)$ is integral at $n=1$, every prime $p$, and base-$2$ pseudoprimes $\ge 341$, requiring the nontrivial multiplier $n$ (in contrast to simple $G$ in Theorem~\ref{thm:hadamard}(2), where no multiplier is needed and the exact integrality set is decidable).}
\label{fig:sharpness}
\end{figure}

\begin{remark}[Sharpness of hypotheses and comparison with prior work]\label{rem:sharpness}
\begin{enumerate}
  \item \emph{Simplicity in Theorem~\ref{thm:pisot}:} Allowing polynomial coefficients in Theorem~\ref{thm:pisot} without requiring the dominant coefficient $P_1(X)$ to be a $d$-th power fails in the sparse setting: for $a(n)=n\cdot 4^n$ ($d=2$, strictly dominant root $4$ at $\infty$), $a(n)=(m\cdot 2^{m^2})^2\in\Q^2$ holds for all $n=m^2$, yet $a(n)$ is not the square of any linear recurrence on any arithmetic progression. By contrast, if $a(n)$ has polynomial coefficients with $P_1(X)=c_1 R_1(X)^d$ ($c_1\in K^\times$, $R_1\in K[X]\setminus\{0\}$), then multiplying $y_m$ by $\widetilde R_1(m)^{d(M-1)}$ clears denominators in the first $M$ terms of the binomial expansion just as in Theorem~\ref{thm:hadamard}, yielding an identity $B_r(m)^d=\widetilde R_1(m)^{d^2(M-1)}a_r(m)$ for a polynomial-exponential recurrence $B_r$; after dividing out $\tilde\beta_1^m$, the remaining roots $\tilde\rho_i,\tilde\gamma_j$ are $w_L$-th powers in $K^\times$ and hence generate a torsion-free multiplicative group by Lemma~\ref{lem:elem}(1); identifying polynomial-exponential recurrences on a $\Z$-basis of that group with the UFD $K[m,T_1^{\pm1},\dots,T_t^{\pm1}]$ forces $\widetilde R_1(m)^{d(M-1)}\mid B_r(m)$, so $b_r(m):=B_r(m)/\widetilde R_1(m)^{d(M-1)}$ is a genuine polynomial-exponential recurrence over $K$ with $a_r(m)=b_r(m)^d$.
  \item \emph{Multiplier sharpness and the simple-versus-non-simple dichotomy:} For $G(n)=n$ (non-simple, double root~$1$) and $F(n)=2^n-2$ over $\Q$ ($w_\Q=2$), Fermat's little theorem gives $F(n)/G(n)\in\Z$ for every prime $n=p$ (all odd primes lying in class $r=1$), yet $(2^n-2)/n$ is not a linear recurrence on any arithmetic progression; multiplying by $\widetilde Q_{r,1}(m)=2m+r=n$ yields $2^n-2$, matching Theorem~\ref{thm:hadamard}(1) ($q_r=1,M_r=1$). Likewise $F(n)=1$, $G(n)=n$ obeys $n\cdot(1/n)=1$ identically while $F(n)/G(n)\in\Z$ holds only at $n=1$. For simple $G$, by contrast, Theorem~\ref{thm:hadamard}(2) removes the polynomial multiplier ($P_r\equiv1$) and completely decides exact $S$-integrality: for instance, for $F(n)=3^n+2^n$, $G(n)=2$, $S=\emptyset$, Case~2 modulo $D=2$ yields $3^n+2^n\equiv1\pmod2$ for all $n\ge1$ and decides $\{n\in\N:F(n)/G(n)\in\Z\}=\{0\}$.
  \item \emph{Comparison with Noubissie~\cite{Noubissie2026}:} Under joint torsion-freeness with no dominant-root hypothesis, Noubissie~\cite[Theorem~14]{Noubissie2026} bounds the \emph{number} of indices $n$ with $F(n)/G(n)\in\cO_{K,S}$ before an algebraic quotient identity must occur, without bounding the size of sporadic indices or computing the multiplier $P(X)$ or quotient recurrence. Under a strictly dominant root of $G$, Theorem~\ref{thm:hadamard} provides the explicit index cutoff $\NHad$, explicit $(\widetilde Q_{r,1}^{M_r},H_r)$, and the exact simple-denominator decision algorithm.
\end{enumerate}
\end{remark}

\section{Discussion}\label{sec:discussion}

\emph{Dependence on the announced theorem.} Every result in this paper uses Theorem~\ref{thm:subspace} (quoted verbatim from~\cite{Alpoge2026} in Appendix~\ref{app:lean}) as its sole effective Diophantine-approximation input, together with elementary height calculus and Lemma~\ref{lem:elem}. Specifically, the effective cutoffs of Theorems~\ref{thm:lvdp}(1), \ref{thm:pisot}, and~\ref{thm:hadamard} rely on two structural features of Theorem~\ref{thm:subspace}: the linearity of the height threshold in $1+H(L)+\log|D_K|+Q_T$, and the complete independence of the output hyperplane height bound $4^r(r+1)^2(1+H(L))$ from $t$, $T$, $d_K$, and $D_K$. The explicit place-uniform sub-exponential growth floor of Theorem~\ref{thm:lvdp}(2) additionally exploits the stated $(t+1)^6(\lfloor\log_2((d_K+1)(t+1))\rfloor+1)^7$ exponent in $\Csub$.

\emph{Relation to adjacent work and variable-$d$ perfect powers.} As detailed in Section~\ref{sec:intro}, Theorem~\ref{thm:lvdp} strictly generalizes the archimedean constant-coefficient and simple-integer lower bounds of~\cite[Theorem~3.2]{GoelReachability2026} and~\cite[Theorem~3.3]{GoelMSO2026} to arbitrary polynomial coefficients, arbitrary number fields, and arbitrary finite or infinite places while adding the sub-exponential rate. On the Pisot side, as noted in~\cite[p.~433]{Zannier2005}, Shorey and Stewart~\cite{ShoreyStewart1987} proved by Baker's method that for a non-degenerate integer recurrence $a(n)$ of order at least~$2$ with a strictly dominant root (excluding single geometric progressions $c\alpha^n$), any solution to $a(n)=b^d$ ($b\in\Z$, $|b|>1$) not lying on an algebraic $d$-th power progression has exponent $d\le d_0(a)$ effectively bounded. Combining that bound with Theorem~\ref{thm:pisot} for each $2\le d\le d_0(a)$ explicitly bounds all sporadic perfect powers $(n,b,d)$ ($d\ge2$, $|b|>1$) and decomposes the set of perfect-power indices into an explicit finite set and finitely many explicit algebraic progressions.

\emph{Open directions.} The strictly dominant-root hypothesis in Theorems~\ref{thm:pisot} and~\ref{thm:hadamard} plays a purely analytic role: it provides the single leading term required to expand $(1+u_m)^{1/d}$ or $(1+v_m)^{-1}$ $v_0$-adically. Two natural problems remain open.

\begin{question}\label{q:open}
\begin{enumerate}
  \item Can the sparse Pisot $d$-th root theorem and sparse Hadamard quotient theorem be made effective without a strictly dominant root at a single place \textup{(}or, first, in the sparse setting with a unique \emph{minimal}-modulus root, extending the all-$n$ minimal-pole case of Rumely and van der Poorten~\cite{RumelyVanDerPoorten1987}\textup{)}?
  \item Does there exist an effective Subspace Theorem whose threshold constant $\Csub(r,R,d_K,t)$ grows polynomially in $t+1$ \textup{(}with hyperplane height bound independent of $t$\textup{)}? By the inversion argument of Section~\ref{sec:growth}, any bound $\Csub\ll_{r,R,d_K}(t+1)^\kappa$ with $\kappa>1$ would immediately sharpen Theorem~\ref{thm:lvdp}(2) from $\exp\bigl(-An(\log\log n)^{7/6}/(\log n)^{1/6}\bigr)$ to $|G(n)|_u\ge M_u^n\exp(-A n^{1-1/\kappa})$ with an explicit $A$ depending on $(G,T)$.
\end{enumerate}
\end{question}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, steered by the author in a continuous critical dialogue, variously with Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author stands behind every result and claim in this paper and assumes full responsibility for its correctness.

\appendix

\section{The statement used from~\texorpdfstring{\cite{Alpoge2026}}{Alp\"oge and collaborator}}\label{app:lean}

Theorem~\ref{thm:subspace} transcribes the Lean statement below from \texttt{EffectiveSubspace.lean} in the archive \texttt{statements\_only.tar.gz} of~\cite{Alpoge2026}. We quote the version of 7 December 2026, with long lines wrapped for printing (imports, namespace wrappers, and blank lines omitted). The archive and file have the following hashes:
{\footnotesize\[
\begin{array}{ll}
\text{SHA-256 of the archive:} & \texttt{8320c39d8c43ba74d4ba5d3b2e3bb87a6340764d1c2e5d923d3f99f848636796},\\
\text{MD5, \texttt{EffectiveSubspace.lean}:} & \texttt{c6152b8b814de95b15fed3e0cd50373b}.
\end{array}
\]}

In the code below, \texttt{affineHeight x} is our projective height $h(\bx)=\frac1{d_K}\log H_K(\bx)$ (no coordinate $1$ is prepended), while \texttt{formHeight l} prepends $1$ and is $h(1,\mathbf l)$. Likewise \texttt{listHeight L} is $H(L)$, \texttt{leftHandSide} is $\Lambda(L,T,f;\bx)$, \texttt{Frames} states that the chosen forms are linearly independent at every infinite place and every place of $T$, and \texttt{singleBound} is $\Csub$. The infinite places carry the exponent \texttt{w.mult}, which is our $\varepsilon_w$. In \texttt{exists\_hyperplane\_of\_singleBound}, the variable \texttt{r} is our dimension $r$ and \texttt{n} is our parameter $t$, which enters \texttt{singleBound} as its last argument.
\begin{Verbatim}[fontsize=\scriptsize,breaklines=true,breakanywhere=true]
def infiniteNorm (w : InfinitePlace K) (x : Fin n → K) : ℝ := ⨆ i : Fin n, w (x i)
def finiteNorm (v : FinitePlace K) (x : Fin n → K) : ℝ := ⨆ i : Fin n, v (x i)
def relativeLogHeight (x : Fin n → K) : ℝ :=
  (∏ w : InfinitePlace K, infiniteNorm w x ^ w.mult) * ∏ᶠ v : FinitePlace K, finiteNorm v x
def affineHeight (x : Fin n → K) : ℝ := Real.log (relativeLogHeight x) / (Module.finrank ℚ K : ℝ)
def formHeight (l : Fin n → K) : ℝ := affineHeight (Fin.cons 1 l : Fin (n + 1) → K)
def listHeight {R : ℕ} (L : Fin R → Fin n → K) : ℝ := ⨆ r : Fin R, formHeight (L r)
def leftHandSide {R : ℕ} (L : Fin R → Fin n → K) (T : Finset (FinitePlace K))
    (fI : InfinitePlace K → Fin n → Fin R) (fF : FinitePlace K → Fin n → Fin R) (x : Fin n → K) : ℝ :=
  (∏ w : InfinitePlace K, ∏ i : Fin n, (w (L (fI w i) ⬝ᵥ x) / infiniteNorm w x) ^ w.mult) *
    ∏ v ∈ T, ∏ i : Fin n, v (L (fF v i) ⬝ᵥ x) / finiteNorm v x
def Frames {R : ℕ} (L : Fin R → Fin n → K) (T : Finset (FinitePlace K))
    (fI : InfinitePlace K → Fin n → Fin R) (fF : FinitePlace K → Fin n → Fin R) : Prop :=
  (∀ w, LinearIndependent K fun i => L (fI w i)) ∧ ∀ v ∈ T, LinearIndependent K fun i => L (fF v i)
def singleBound (n R d t : ℕ) : ℕ :=
  2 ^ ((16 * (n + R + 1)) ^ (3 * n + 70)
    * ((d + 1) ^ 7 * (t + 1) ^ 6 * (Nat.log 2 ((d + 1) * (t + 1)) + 1) ^ 7))
def exists_hyperplane_of_singleBound : Prop := ∀ (r R n : ℕ) (K : Type) [Field K] [NumberField K]
    (L : Fin R → Fin r → K) (T : Finset (FinitePlace K)) (fI : InfinitePlace K → Fin r → Fin R)
    (fF : FinitePlace K → Fin r → Fin R) (hr : 2 ≤ r) (hF : Frames L T fI fF) (x : Fin r → K)
    (hx : x ≠ 0)
    (hle : leftHandSide L T fI fF x ≤ Real.exp (-(r + 1 / ((n : ℝ) + 1)) * finrank ℚ K * affineHeight x))
    (hlt : singleBound r R (finrank ℚ K) n * (1 + listHeight L + Real.log |(discr K : ℝ)| +
        ∑ v ∈ T, Real.log (Ideal.absNorm v.maximalIdeal.asIdeal)) < affineHeight x),
    ∃ y : Fin r → K, y ≠ 0 ∧ y ⬝ᵥ x = 0 ∧ affineHeight y ≤ 4 ^ r * (r + 1) ^ 2 * (1 + listHeight L)
\end{Verbatim}

\end{document}